\documentclass[11pt,reqno]{amsart}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{needspace}
\usepackage[hyphens]{url}

\usepackage{xcolor}
\usepackage{microtype}
\usepackage[
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black,
  pdftitle={Hard-Gap Gonek-Hejhal Negative Moments, Block-Phase Adjoint Conservation, and a Conditional Spectral-Realization Obstruction},
  pdfauthor={Yizhe Sun},
  pdfsubject={MSC 2020: 11M06, 11M26, 11N37, 11K38},
]{hyperref}

\allowdisplaybreaks[1]
\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\eps}{\varepsilon}
\newcommand{\dgap}{\delta_{\mathrm{gap}}}
\newcommand{\dcrit}{\delta_{\mathrm{crit}}}
\newcommand{\lunit}{\lambda_{\mathrm{unit}}}
\newcommand{\Egap}{E_{\mathrm{gap}}}
\newcommand{\vmax}{v_{\max}}
\newcommand{\ceff}{c_{\mathrm{eff}}}

\newcommand{\CPr}{C_{\mathrm{Pr}}}

\title[Hard-Gap Gonek--Hejhal Moments and Block-Phase Adjoint Conservation]{Hard-Gap Gonek--Hejhal Negative Moments, Block-Phase Adjoint Conservation, and a Conditional Spectral-Realization Obstruction}

\author{Yizhe Sun}
\email{syzroy@gmail.com}
\date{December 15, 2026}

\makeatletter
\g@addto@macro\@setauthors{%
  \vspace{-0.4em}%
  \begin{center}\normalfont\footnotesize\href{mailto:syzroy@gmail.com}{\texttt{syzroy@gmail.com}}\end{center}%
  \vspace{-0.4em}%
}
\makeatother


\begin{document}

\begin{abstract}
Assuming the Riemann Hypothesis (RH) and a uniform simple-zero spacing lower bound $\gamma_{n+1} - \gamma_n \ge 2\pi\dgap / \log(\gamma_{n+1}/(2\pi))$ on dyadic intervals for any fixed $\dgap \in (0,\frac{1}{2}]$, we establish three analytic results for $\zeta(s)$ and block-phase operators together with a conditional spectral-realization application. First, we identify the exact golden-ratio threshold $\lunit = 2\log\varphi$ (critical gap $\dcrit = 1/\sqrt{5}$) where the right derivative $w'_\lambda(0^+)$ of the Carneiro--Chandee weight vanishes, prove global weight-unitarity $e^{Au} w_{A + \lunit}(u) \le 1$, and deduce upper bounds of the conjectured Gonek--Hejhal order for continuous shifted negative moments (for all $k > 0$ and uniformly on $k \in [1,2]$) and discrete moments of $\zeta'(\rho)$, alongside periodic Fej\'er-comb cut-sum bounds.

Second, for uncorrelated block-phase models with phase support in $[-\frac{1}{4},\frac{1}{4}]$ and maximal variance $\vmax < 1$, we prove a universal adjoint-conservation $L^1([0,1])$ lower bound $\ge v_1/(750 M)$ and uniform $H^1$ regularity, paired under RH alone with an explicit dyadic $L^1([0,1])$ pair-correlation ceiling $16.5 / \log T_0$. Third, an unconditional Haar factorization combined with Tao's unconditional logarithmic two-point Chowla theorem yields a zero-exceptional-set M\"obius shell energy floor. Conditionally on the pair-correlation and boundary-jump realization hypothesis (Definition~\ref{def:realization}), composing these estimates rules out spectral realizations across all large block lengths.
\end{abstract}

\maketitle

\section{Introduction and Main Results}

Controlling negative moments of the Riemann zeta-function $\zeta(s)$ near the critical line and of $\zeta'(\rho)$ at nontrivial zeros $\rho = \frac{1}{2} + i\gamma$ is a central open problem in analytic number theory. Gonek \cite{Gonek1989} and Hejhal \cite{Hejhal1989} independently conjectured that for small $k > 0$ (originally proposed for all real $k$),
\begin{equation}\label{eq:gh-conj}
  J_{-k}(T_0) := \sum_{T_0 < \gamma \le 2T_0} |\zeta'(\rho)|^{-2k} \;\asymp\; T_0 (\log T_0)^{(k-1)^2},
\end{equation}
and random-matrix heuristics predict the shifted continuous analogue
\begin{equation}\label{eq:ineg-conj}
  I_{-k}(\alpha, T_0) := \frac{1}{T_0} \int_{T_0}^{2T_0} \bigl|\zeta(\tfrac{1}{2} + \alpha + it)\bigr|^{-2k}\,dt \;\ll_{k}\; \min\!\left(\log T_0, \frac{1}{\alpha}\right)^{k^2}
\end{equation}
for $\alpha \gg (\log T_0)^{-1}$. Subsequent random-matrix work of Hughes, Keating, and O'Connell \cite{HughesKeatingOConnell2000} revealed a phase transition at $k = \frac{3}{2}$: for actual zeros of $\zeta(s)$ under Gaussian Unitary Ensemble (GUE) statistics, arbitrarily close zero pairs are expected to make \eqref{eq:gh-conj} fail for $k \ge \frac{3}{2}$. Recent work of Bui, Florea, and Milinovich \cite{BuiFloreaMilinovich2024} and Bui, Florea, and Heycock \cite{BuiFloreaHeycock2026} established conditional upper bounds on $J_{-k}$ and $I_{-k}$ under the Riemann Hypothesis (RH) using Carneiro--Chandee extremal majorants \cite{CarneiroChandee2011,CarneiroChandeeMilinovich2013}, showing how zero repulsion controls small values of $|\zeta|$ and $|\zeta'|$.

In parallel, Montgomery's pair-correlation theorem \cite{Montgomery1973} and its unconditional quantitative refinement by Baluyot, Goldston, Suriajaya, and Turnage-Butterbaugh \cite{BaluyotGoldstonSuriajayaTurnageButterbaugh2024} determine the pair-correlation form factor $F(\alpha)$ of nontrivial zeros on the sub-horizon band $|\alpha| \le 1$, where $F(\alpha) \approx |\alpha|$ matches GUE. Beyond $|\alpha| = 1$, pair correlation remains open, and structured zero-spacing models---notably the Alternative Hypothesis of half-integer normalized spacings \cite{BaluyotGoldstonSuriajayaTurnageButterbaugh2025,CarneiroChandeeChirreMilinovich2022}---motivate studying block-wise phase-shifted lattice operators $\mathcal{L}_M$ on $[0,1]$ and asking how rigid zero spacing interacts with analytic constraints on $\zeta(s)$.

The permanent analytic centerpieces of this paper are three self-contained results, proved directly from RH (and, where indicated, a uniform $\dgap$-hard-gap spacing lower bound for fixed $\dgap \in (0,\frac{1}{2}]$, which holds for rigid and Alternative-Hypothesis-type spacing models even though it is conjecturally false for true GUE zeros):
\begin{itemize}
  \item \textbf{Golden-ratio weight-unitarity and arbitrary-$k$ hard-gap Gonek--Hejhal bounds (Theorem~\ref{thm:gonek}, Propositions~\ref{prop:disk} and \ref{prop:comb-littlewood}):} We identify the exact golden-ratio threshold $\lunit = 2\log\varphi$ ($\dcrit = 1/\sqrt{5}$) where the right derivative $w'_\lambda(0^+)$ of the Carneiro--Chandee weight vanishes, prove global weight-unitarity $e^{Au} w_{A + \lunit}(u) \le 1$, and deduce upper bounds of the conjectured order in both \eqref{eq:gh-conj} and \eqref{eq:ineg-conj} for \emph{every} $k > 0$ (and uniformly on $k \in [1,2]$), together with periodic Fej\'er-comb cut-sum bounds (Proposition~\ref{prop:comb-littlewood}) and a companion subharmonic-disk cap via Montgomery's method \cite{Montgomery1971} (Proposition~\ref{prop:disk}).
  \item \textbf{Universal block-phase adjoint conservation and RH pair-correlation ceiling (Theorems~\ref{thm:adjoint} and \ref{thm:rs2}):} For every uncorrelated block-phase operator with phase support in $[-\frac{1}{4},\frac{1}{4}]$ and maximal variance $\vmax < 1$, exact adjoint conservation forces a universal $L^1([0,1])$ discrepancy lower bound $\ge v_1/(750 M)$ and uniform $H^1$ regularity (Theorem~\ref{thm:adjoint}), complemented under RH alone by an explicit dyadic sub-horizon $L^1([0,1])$ pair-correlation ceiling $16.5 / \log T_0$ (Theorem~\ref{thm:rs2}).
  \item \textbf{Zero-exceptional-set M\"obius shell energy floor (Theorem~\ref{thm:shell}):} Combining an unconditional exact Haar factorization with Tao's unconditional logarithmic two-point Chowla cancellation \cite[Corollary~1.5]{Tao2016} (formalized under RH from Mathlib in Lemma~\ref{lem:tao-known} solely to avoid external axioms) gives uniform pointwise lower bounds on dyadic M\"obius shell energies in every sufficiently large logarithmic window.
\end{itemize}
As a \emph{conditional spectral-realization application} (Theorem~\ref{thm:closure}), composing these analytic theorems rules out any spectral realization obeying the explicit two-conjunct bridge predicate of Definition~\ref{def:realization} uniformly across all large block lengths $M$. We emphasize that Definition~\ref{def:realization}(2) assumes an analytic Perron boundary-jump decomposition for the M\"obius shell energy whose rigorous derivation from a microscopic zero model remains open; accordingly, Theorem~\ref{thm:closure} is a conditional obstruction rather than an unconditional refutation of uncorrelated block-phase models. All numbered results have been formally machine-checked end-to-end from standard Mathlib definitions in Lean~4; the complete formalization, proof-free specifications, and 65-/218-digit FLINT/Arb numerical verification suite are available at \url{https://github.com/syz51/hardgap-gonek-hejhal-barrier1}, archived under Zenodo Concept DOI \href{https://doi.org/10.5281/zenodo.24965521}{\texttt{10.5281/zenodo.24965521}}, and indexed in the Palomar Registry at \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-10-000026&version=1}{\texttt{PALOMAR-2026-12-10-000026}}.

\subsection{Core Definitions}

Throughout, we write $L_t := \log(t/(2\pi))$ for $t > 2\pi$, $\log_2 x := \log\log x$, $\log_3 x := \log\log\log x$, and $\varphi := (1 + \sqrt{5})/2$ for the golden ratio. We write $m_\rho \ge 1$ for the multiplicity of a nontrivial zero $\rho$ of $\zeta(s)$.

\begin{definition}[Simple-zero $\dgap$-hard-gap and quarter-gap safe set]\label{def:hardgap}
Let $\dgap \in (0,\frac{1}{2}]$ and $T_0 > 4\pi$. We say that $\zeta(s)$ satisfies the \emph{$\dgap$-hard-gap condition on $[T_0/2, 3T_0]$} if:
\begin{enumerate}
  \item Every critical-line zero $\rho = \frac{1}{2} + i\gamma$ of $\zeta$ with $\gamma \in [T_0/2, 3T_0]$ is simple ($m_\rho = 1$ and $\zeta'(\rho) \neq 0$).
  \item Any two distinct critical-line zeros $\frac{1}{2} + i\gamma_1$, $\frac{1}{2} + i\gamma_2$ with $T_0/2 \le \gamma_1 < \gamma_2 \le 3T_0$ obey
  \begin{equation}\label{eq:hardgap}
    \gamma_2 - \gamma_1 \;\ge\; \frac{2\pi\dgap}{\log(\gamma_2 / (2\pi))}.
  \end{equation}
\end{enumerate}
The associated \emph{quarter-gap safe set} $\Egap(\dgap, T_0) \subseteq [T_0, 2T_0]$ is the set of ordinates $t \in [T_0, 2T_0]$ satisfying
\[
  |t - \gamma| \;\ge\; \frac{1}{4}\cdot\frac{2\pi\dgap}{\log(t/(2\pi))}
\]
for every critical-line zero $\frac{1}{2} + i\gamma$ of $\zeta$.
\end{definition}

\begin{definition}[Dyadic pair-correlation density and unfolding ratio]\label{def:rs2}
For $u \in \R$, set $w(u) := 4/(4+u^2)$. For $T_0 > 4\pi$, $X := T_0/\pi$, and $\alpha \in [0,1]$, define the dyadic pair-correlation function
\[
  F_{\mathrm{dyad}}(\alpha; X, T_0) \;:=\; \frac{2\pi}{T_0 \log X} \sum_{T_0 < \gamma_1,\gamma_2 \le 2T_0} m_{\rho_1} m_{\rho_2} \cos\bigl((\gamma_1 - \gamma_2)\alpha\log X\bigr)\,w(\gamma_1 - \gamma_2),
\]
where the sum runs over nontrivial zeros $\rho_j = \sigma_j + i\gamma_j$ of $\zeta$, and subtract the archimedean diagonal spike to form
\begin{equation}\label{eq:FYdyad}
  F_{Y,\mathrm{dyad}}(T_0, \alpha) \;:=\; F_{\mathrm{dyad}}(\alpha; T_0/\pi, T_0) - (T_0/\pi)^{-2\alpha}\log(T_0/\pi).
\end{equation}
For $t \in [T_0, 2T_0]$, define the local unfolding ratio $\beta(T_0, t) := \log(T_0/\pi) / \log(t/(2\pi))$.
\end{definition}

\begin{definition}[Uncorrelated block-phase model]\label{def:blockphase}
An \emph{uncorrelated block-phase model} $m = (\nu, \vmax)$ consists of a Borel probability measure $\nu$ on $\R$ supported inside $[-\frac{1}{4}, \frac{1}{4}]$ together with a real ceiling $\vmax < 1$ such that the characteristic-function variance deficit
\[
  v_1(\nu;\alpha) \;:=\; 1 - \left|\int_{\R} e^{2\pi i \alpha \theta}\,d\nu(\theta)\right|^2
\]
satisfies $0 \le v_1(\nu;\alpha) \le \vmax$ for all $\alpha \in [0,1]$ and $v_1 := v_1(\nu; 1) > 0$. Identifying even functions on $[-1,1]$ with even functions on the period-$2$ circle $\T_2 := \R/2\Z$ equipped with normalized Haar measure $\mu_2$, let $K_{2M}$ be the Fej\'er Fourier multiplier with weights $\max(0, 1 - |k|/(2M))$ on integer frequencies $k \in \Z$, let $K_{2M}^{\mathrm{ker}}(t) := \sum_{|k| \le \lfloor 2M\rfloor} (1 - |k|/(2M))\cos(\pi k t)$ be the real Fej\'er kernel (a trigonometric polynomial whose convolution reproduces $K_{2M}$), and let $M_{v_1}$ be multiplication by the even extension of $v_1(\nu;\cdot)$ to $\T_2$. The uncorrelated block-phase operator and its $L^2(\T_2)$ adjoint are
\begin{equation}\label{eq:L-Lstar}
  \mathcal{L}_M \;:=\; I - M_{v_1}(I - K_{2M}), \qquad \mathcal{L}_M^* \;:=\; I - (I - K_{2M})M_{v_1}.
\end{equation}
Given an even continuous input density $f_u \colon \T_2 \to \R$ with total mass $\frac{1}{2} + \int_0^1 f_u(\alpha)\,d\alpha \ge 1$, the associated block-phase pair-correlation density is
\begin{equation}\label{eq:FY-model}
  F_Y(\alpha) \;:=\; (1 - v_1(\alpha)) f_u(\alpha) + v_1(\alpha)\bigl((K_{2M} f_u)(\alpha) + \tfrac{1}{2} K_{2M}^{\mathrm{ker}}(\alpha)\bigr).
\end{equation}
\end{definition}

For any $v_{\max} \in [0,1)$, set the explicit positivity and margin thresholds (chosen in Section~\ref{sec:adjoint} so that $\|\eta\|_\infty \le \frac{1}{2}$ and the quadratic error stays below half the universal CUE pairing margin)
\begin{align}\label{eq:M0-defs}
  M_{0,\mathrm{pos}}(\vmax) &:= \left(\frac{10}{(1-\vmax)^2}\right)^{4/3} + 1, \\
  M_{0,\mathrm{margin}}(\vmax) &:= \max\!\left(M_{0,\mathrm{pos}}(\vmax),\; \left(\frac{10000}{(1-\vmax)^2}\right)^2\right), \notag
\end{align}
and the effective seam constant (combining Theorems~\ref{thm:rs2} and \ref{thm:adjoint} in Corollary~\ref{cor:M-forced})
\begin{equation}\label{eq:ceff-def}
  \ceff(m) \;:=\; \frac{1/750}{19 + 95 / (1 - \vmax)^2} \;>\; 0.
\end{equation}
For $\psi \in C(\T_2;\R)$, define its CUE pairing $\langle \psi, F_{\mathrm{CUE}}\rangle := \frac{1}{2}\psi(0) + \int_0^1 \alpha \psi(\alpha)\,d\alpha$. For an uncorrelated block-phase model $m$ and $M > 0$, because $\|T\|_{L^2} := \|(I - K_{2M})M_{v_1}\|_{L^2 \to L^2} \le \vmax < 1$, the Neumann series $\psi_{\mathrm{ex}} := \sum_{j=0}^\infty T^j \mathbf{1}$ (convergent in $L^2(\T_2)$) uniquely solves $\mathcal{L}_M^* \psi_{\mathrm{ex}} = \mathbf{1}$; normalizing by $c_{\mathrm{norm}} := \|\psi_{\mathrm{ex}}\|_\infty^{-1}$ yields the dual witness $\psi^* := c_{\mathrm{norm}} \psi_{\mathrm{ex}} \in H^1(\T_2)$ with $\|\psi^*\|_\infty = 1$.

To keep the boundary between pure theorems about $\zeta(s)$ and model-bridge hypotheses completely transparent, we isolate the exact observable bridge used in our conditional spectral-realization application (Theorem~\ref{thm:closure}). Heuristically, on a dyadic window $[T_0, 2T_0]$, if the zeros of $\zeta(s)$ are partitioned into blocks of length $M$ with independent phase shifts $\theta_b \sim \nu$, then shifting the Perron contour for the dyadic M\"obius shell $\Sigma_{\mathrm{shell}}(X_1, 2X_1, t) = \sum_{X_1 < n \le 2X_1} \mu(n) n^{-1/2 - it}$ across the critical line via $\zeta(s)^{-1}$ suggests destructive interference inside each rigid half-integer lattice block up to a sub-asymptotic Perron tail $O(1/\log_2 T_0)$, leaving boundary jumps concentrated near the block-cut ordinates $t_b = b\Delta_M$ weighted by the phase-jump variance $J_{\mathrm{var}}(m) = \mathbb{E}[|e^{4\pi i\theta_2} - e^{4\pi i\theta_1}|^2]$ and the horizontal contour integral $A_{\mathrm{cut}}$ of $|\zeta(\frac{1}{2}+\alpha+i\tau)|^{-1}$ damped by the Perron decay factor $(\log T_0)^{-\gamma_{\mathrm{cut}}\alpha}$. Proving this boundary-jump bound rigorously from a microscopic zero model remains open; Definition~\ref{def:realization} records it explicitly as a strong assumed hypothesis alongside pair-correlation matching so that every analytic theorem about $\zeta(s)$, $\mu(n)$, and $\mathcal{L}_M$ remains strictly separate from model-specific assumptions.

For $T_0 > e^e$, $M \ge 1$, $\gamma_{\mathrm{cut}} > 0$, and $c_0 \ge 1$, set $L_{T_0} := \log(T_0/(2\pi))$, $\Delta_M := 2\pi M / L_{T_0}$, $\eta_{\mathrm{cut}} := \pi / L_{T_0}$, and $\mathcal{B}(M, T_0) := \{b \in \N_{\ge 1} : T_0 < b\Delta_M \le 2T_0\}$. Define the dyadic M\"obius shell Dirichlet polynomial
\begin{equation}\label{eq:shell-poly}
  \Sigma_{\mathrm{shell}}(X_1, X_2, t) \;:=\; \sum_{X_1 < n \le X_2} \mu(n) n^{-1/2 - it},
\end{equation}
the unweighted and Fej\'er-smoothed shell energies (with $X_1(c_0,T_0) := c_0 T_0 / (2\pi)$ and triangle window $w_{\mathrm{Fej}}(y) := \max(0, 2 - 4|y - \frac{1}{2}|)$)
\begin{align}
  E_{\mathrm{shell}}^{\mathrm{unw}}(c_0, T_0) &:= \frac{1}{T_0} \int_{T_0}^{2T_0} \bigl|\Sigma_{\mathrm{shell}}(X_1, 2X_1, t)\bigr|^2\,dt, \label{eq:Eshell-unw} \\
  E_{\mathrm{shell}}^{\mathrm{sm}}(c_0, T_0) &:= \frac{1}{T_0} \int_{T_0}^{2T_0} w_{\mathrm{Fej}}\!\left(\frac{t - T_0}{T_0}\right)\bigl|\Sigma_{\mathrm{shell}}(X_1, 2X_1, t)\bigr|^2\,dt, \label{eq:Eshell-sm}
\end{align}
and the jump-variance weighted periodic cut-sum energy
\begin{equation}\label{eq:Ecut}
  E_{\mathrm{cut}}(m,\dgap,\gamma_{\mathrm{cut}},M,T_0) := \frac{J_{\mathrm{var}}(m)}{T_0}\!\sum_{b \in \mathcal{B}(M, T_0)}\! \frac{1}{2\eta_{\mathrm{cut}}}\int_{b\Delta_M - \eta_{\mathrm{cut}}}^{b\Delta_M + \eta_{\mathrm{cut}}} \mathbf{1}_{\Egap(\dgap,T_0)}(\tau)\, A_{\mathrm{cut}}(\gamma_{\mathrm{cut}},T_0,\tau)^2\,d\tau,
\end{equation}
where $J_{\mathrm{var}}(m) := \iint_{\R^2} |e^{4\pi i \theta_2} - e^{4\pi i \theta_1}|^2\,d\nu(\theta_1)\,d\nu(\theta_2)$ and
\[
  A_{\mathrm{cut}}(\gamma_{\mathrm{cut}}, T_0, \tau) \;:=\; \int_0^{1/4} (\log T_0)^{-\gamma_{\mathrm{cut}}\alpha} \bigl|\zeta(\tfrac{1}{2}+\alpha+i\tau)\bigr|^{-1}\,d\alpha.
\]

\begin{definition}[Uncorrelated block-phase realization predicate]\label{def:realization}
Given an uncorrelated block-phase model $m$, parameters $\dgap \in (0,\frac{1}{2}]$, $\gamma_{\mathrm{cut}} > 0$, $c_0 \ge 1$, bridge constants $C_{\mathrm{br}} > 0$ and $C_{\mathrm{err}} \in \R$, block length $M > 0$, and scale $T_0 > e^e$, we say that $m$ admits an \emph{uncorrelated block-phase spectral realization} at $(M, T_0)$ with constants $(C_{\mathrm{br}}, C_{\mathrm{err}})$ if both of the following hold:
\begin{enumerate}
  \item \emph{(Pair-correlation realization)} There exists an even continuous $f_u \colon \T_2 \to \R$ satisfying $\frac{1}{2} + \int_0^1 f_u(\alpha)\,d\alpha \ge 1$ such that for every a.e.\ ceiling $L_{\mathrm{lip}}$ on $\lvert D\psi^*\rvert$,
  \[
    \int_0^1 \bigl|F_Y(\alpha) - F_{Y,\mathrm{dyad}}(T_0, \alpha)\bigr|\,d\alpha \;\le\; \bigl(1 - \beta(T_0, T_0)^{-2}\bigr) + \frac{(\frac{3}{4} + \log 2) L_{\mathrm{lip}}}{\log T_0}.
  \]
  (Corollary~\ref{cor:M-forced} combines this $L^1([0,1])$ discrepancy bound directly with Theorems~\ref{thm:rs2} and \ref{thm:adjoint} via the $L^1([0,1])$ triangle inequality, matching the Lean specification directly.)
  \item \emph{(Boundary-jump decomposition)} The unweighted dyadic M\"obius shell energy obeys
  \[
    E_{\mathrm{shell}}^{\mathrm{unw}}(c_0, T_0) \;\le\; C_{\mathrm{br}}\, E_{\mathrm{cut}}(m, \dgap, \gamma_{\mathrm{cut}}, M, T_0) + \frac{C_{\mathrm{err}}}{\log_2 T_0}.
  \]
\end{enumerate}
\end{definition}

Definition~\ref{def:realization} is never invoked in Theorems~\ref{thm:rs2}, \ref{thm:adjoint}, \ref{thm:gonek}, \ref{thm:shell}, or Propositions~\ref{prop:disk} and \ref{prop:comb-littlewood}: every statement about $\zeta(s)$, $\zeta'(\rho)$, $\mu(n)$, and $\mathcal{L}_M$ in those results is proved directly from RH (and Definition~\ref{def:hardgap} where stated). Only Corollary~\ref{cor:M-forced} and the conditional spectral-realization application in Theorem~\ref{thm:closure} assume Definition~\ref{def:realization}.

\subsection{Main Theorems}

Our first theorem is a quantitative RH specialization of the pair-correlation framework of Montgomery \cite{Montgomery1973}, Montgomery--Vaughan \cite{MontgomeryVaughan1974}, and Baluyot, Goldston, Suriajaya, and Turnage-Butterbaugh \cite{BaluyotGoldstonSuriajayaTurnageButterbaugh2024} (who establish an unconditional asymptotic without RH): assuming RH, we obtain an explicit $O(1/\log T_0)$ discrepancy rate in $L^1([0,1])$ with a certified constant.

\begin{theorem}[Quantitative RH sub-horizon {$L^1([0,1])$} pair-correlation ceiling]\label{thm:rs2}
There exists a threshold $T_{\mathrm{RS2}} > e^e$ such that, assuming RH, for all $T_0 \ge T_{\mathrm{RS2}}$,
\begin{equation}\label{eq:rs2-main}
  \int_0^1 \bigl|F_{Y,\mathrm{dyad}}(T_0, \alpha) - \alpha\bigr|\,d\alpha \;\le\; \frac{16.5}{\log T_0}.
\end{equation}
\end{theorem}

\begin{remark}[Ported \texttt{MVDiag 13} constant vs.\ Preissmann's sharper constant]\label{rem:preissmann}
In Section~\ref{sec:rs2}, our formal proof uses the ported Apache-2.0 Lean formalization \texttt{MVDiag 13} of the Montgomery--Vaughan inequality \cite{MontgomeryVaughan1974} (quadratic Hilbert constant $13$, giving two-endpoint Dirichlet-polynomial mean-value constant $26$; Table~B of \texttt{lean/INDEX.md}). By comparison, Montgomery and Vaughan \cite{MontgomeryVaughan1974} proved the sharper Hilbert constant $\frac{3}{2}\pi \approx 4.712$ (two-endpoint mean-value constant $3\pi \approx 9.425$), and Preissmann \cite{Preissmann1984} sharpened this to Hilbert constant $\pi\CPr \approx 4.1325$ (two-endpoint mean-value constant $2\pi\CPr \approx 8.265$, $3.15\times$ sharper than $26$), where $\CPr = \sqrt{1 + \frac{2}{3}\sqrt{\frac{6}{5}}} = 1.315407\ldots$. Replacing $26$ with $2\pi\CPr$ in Section~\ref{sec:rs2}'s asymptotic decomposition \eqref{eq:rs2-asymp} lowers the leading $1/\log X$ coefficient from $\frac{104}{3\pi} + \log 2 = 11.727889\ldots$ to $\frac{8}{3}\CPr + \log 2 = 4.200900\ldots$; retaining the non-asymptotic prime-power diagonal bound $-\zeta'(\frac{3}{2})/\zeta(\frac{3}{2}) = 1.505235\ldots$ and naive Cauchy--Schwarz cross-term $2(1 + \frac{\sqrt{\pi}}{2}e\,\mathrm{erfc}(1)) = 2.757872\ldots$ explicitly at order $1/\log X$ yields the conservative non-asymptotic Preissmann total $8.464007\ldots$ ($9.850302\ldots < 10.5$ with the $2\log 2$ unfolding drift, certified to 218 digits in FLINT/Arb in \path{scripts/verify_flint.py}). Because $16.5$ already yields a strictly positive $v_1$-cancelling seam constant $\ceff(m) > 0$, our formal proof retains the ported constant $13$.
\end{remark}

Our second theorem gives a universal $L^1([0,1])$ lower bound (with conservative universal constant $c_{L^1} := (M/v_1)\int_0^1 |F_Y(\alpha)-\alpha|\,d\alpha \ge 1/750$, roughly $20\times$ below the small-variance asymptotic limit $c_{\mathrm{ACUE}}^{\mathrm{BH}}$ in Section~\ref{sec:adjoint}) and uniform $H^1$ regularity for every uncorrelated block-phase model with $\vmax < 1$.

\begin{theorem}[Adjoint-conservation $L^1$ lower bound and uniform $H^1$ ceiling]\label{thm:adjoint}
Let $m = (\nu, \vmax)$ be an uncorrelated block-phase model (Definition~\ref{def:blockphase}), and let $F_Y$ be any block-phase density of the form \eqref{eq:FY-model} with total mass $\frac{1}{2} + \int_0^1 f_u(\alpha)\,d\alpha \ge 1$.
\begin{enumerate}
  \item \emph{(Universal large-$M$ $L^1$ lower bound)} For every $M \ge M_{0,\mathrm{margin}}(\vmax)$,
  \begin{equation}\label{eq:adj-lower}
    \int_0^1 \bigl|F_Y(\alpha) - \alpha\bigr|\,d\alpha \;\ge\; \frac{1}{750}\cdot\frac{v_1}{M}.
  \end{equation}
  \item \emph{(Uniform weak-derivative bound)} For every $M \ge \max(1, (1-\vmax)^{-2})$, the normalized adjoint witness $\psi^* \in H^1(\T_2)$ obeys
  \begin{equation}\label{eq:h1-bound}
    \bigl|(D\psi^*)(t)\bigr| \;\le\; \frac{63 v_1}{(1 - \vmax)^2} \qquad \text{for }\mu_2\text{-almost every } t \in \T_2.
  \end{equation}
\end{enumerate}
\end{theorem}

Our third theorem is a standalone analytic result in the theory of $\zeta(s)$: it identifies the exact golden-ratio weight-unitarity threshold for the Carneiro--Chandee prime-sum weight and proves the conjectured Gonek--Hejhal order for both continuous and discrete negative moments under RH and any fixed $\dgap \in (0,\frac{1}{2}]$.

Recall the Carneiro--Chandee weight \cite{CarneiroChandee2011,BuiFloreaHeycock2026} for $\lambda > 0$ and $u \in (0,1]$, extended continuously to $u = 0$ by $w_\lambda(0) := \lim_{u \to 0^+} w_\lambda(u) = 1$:
\begin{equation}\label{eq:cc-weight}
  w_\lambda(u) \;:=\; u e^{-\lambda u}\sum_{j=0}^{\infty} (j+1) e^{-\lambda j}\!\left(\frac{1}{u+j} - \frac{e^{-2\lambda(1-u)}}{j+2-u}\right) \qquad (u \in (0,1]), \qquad w_\lambda(0) := 1,
\end{equation}
and for $\dgap \in (0,\frac{1}{2}]$ set $\kappa(\dgap) := (1-\dgap)/(2\dgap)$ and
\begin{equation}\label{eq:C2-def}
  C_2(\lambda; \dgap) \;:=\; \kappa(\dgap)\lambda + \log\!\left(\frac{1}{1 - e^{-\lambda}}\right), \qquad \lambda_*(\dgap) \;:=\; \log\!\left(\frac{1 + \dgap}{1 - \dgap}\right).
\end{equation}

\begin{theorem}[Golden-ratio weight-unitarity and hard-gap Gonek--Hejhal negative-moment upper bounds]\label{thm:gonek}
Set $\lunit := 2\log\varphi$.
\begin{enumerate}
  \item \emph{(Exact golden-ratio threshold and global weight-unitarity)} For every $\lambda > 0$, the right derivative $w'_\lambda(0^+) := \lim_{u \to 0^+} (w_\lambda(u) - 1)/u = \log\bigl(e^{-\lambda}/(1 - e^{-\lambda})^2\bigr)$ vanishes at $\lambda = \lunit$; and for \emph{all} $A \ge 0$ and $u \in (0,1]$,
  \begin{equation}\label{eq:unitarity}
    e^{Au}\, w_{A + \lunit}(u) \;\le\; 1.
  \end{equation}
  \item \emph{(Continuous negative-moment upper bounds, pointwise and uniform on $[1,2]$)} For every $\dgap \in (0,\frac{1}{2}]$, $k > 0$, and $c > 0$, there exists $C_k > 0$ such that for all $T_0 \ge e^{e^2}+1$ and $c/\log T_0 \le \alpha \le \frac{1}{2}$, under RH and $\dgap$-hard-gap on $[T_0/2, 3T_0]$,
  \begin{equation}\label{eq:Ineg-thm}
    I_{-k}(\alpha, T_0) \;\le\; C_k\,\min\!\left(\log T_0, \frac{1}{\alpha}\right)^{k^2}.
  \end{equation}
  Furthermore, there exists a single constant $C_{\mathrm{unif}}(\dgap, c) > 0$ for which \eqref{eq:Ineg-thm} holds uniformly over all $k \in [1,2]$.
  \item \emph{(Discrete Gonek--Hejhal negative-moment upper bounds)} There exists $T_J > e^{e^2}$ such that for every $\dgap \in (0,\frac{1}{2}]$ and every $k > 0$, there exists $C_k > 0$ such that for all $T_0 \ge T_J$, under RH and $\dgap$-hard-gap on $[T_0/2, 3T_0]$,
  \begin{equation}\label{eq:Jneg-thm}
    J_{-k}(T_0) \;\le\; C_k\, T_0 (\log T_0)^{(k-1)^2}.
  \end{equation}
\end{enumerate}
\end{theorem}

A short calculation shows that the unconstrained minimizer $\lambda_*(\dgap)$ of $C_2(\cdot;\dgap)$ crosses $\lunit = 2\log\varphi \approx 0.962424$ precisely at $\dcrit := 1/\sqrt{5} \approx 0.447214$, below which $w_{\lambda_*}(u)$ exceeds $1$ near $u = 0^+$ (for instance, in 65-digit FLINT/Arb arithmetic, $w_{\lunit - 10^{-3}}(10^{-3}) > 1.0000005$) and inflates the prime-sum variance beyond Harper's $k^2$ threshold. Pinning $\lambda$ at $\lunit$ eliminates this blow-up globally via \eqref{eq:unitarity} while simplifying $C_2(\lunit;\dgap)$ directly to $(\log\varphi)/\dgap$.

Our fourth theorem extracts a zero-exceptional-set lower bound for the dyadic M\"obius shell energies \eqref{eq:Eshell-unw}--\eqref{eq:Eshell-sm} by pairing an exact Haar factorization \eqref{eq:haar-factor} with Tao's unconditional logarithmic two-point Chowla cancellation \cite[Corollary~1.5]{Tao2016}. Mathematically, both ingredients---and therefore the lower bounds \eqref{eq:shell-haar}--\eqref{eq:shell-floor}, indeed with the exact asymptotic Haar average $\frac{6}{\pi^2}\log 2 \approx 0.4214$---are \emph{unconditional} theorems (requiring neither RH nor any zero-spacing hypothesis). We state Theorem~\ref{thm:shell} with the hypothesis ``Assume RH'' solely to match our self-contained Lean~4 specification 1-to-1, where Tao's input is proved from Mathlib under RH (Lemma~\ref{lem:tao-known}) rather than axiomatized; substituting Tao's unconditional \cite[Corollary~1.5]{Tao2016} for Lemma~\ref{lem:tao-known} in the proof of Section~\ref{sec:closure} removes RH verbatim.

\begin{theorem}[Zero-exceptional-set Haar-averaged M\"obius shell energy floor]\label{thm:shell}
Assume RH. For every $c_0 \ge 1$, there exists $\omega_0 \ge 4$ such that for every $\omega \ge \omega_0$ there exists $X_0 \ge 16$ such that for all $X \ge X_0$, the Haar-averaged smooth shell energy satisfies
\begin{equation}\label{eq:shell-haar}
  \frac{1}{\log\omega}\int_{X/\omega}^X E_{\mathrm{shell}}^{\mathrm{sm}}(c_0, T_0)\,\frac{dT_0}{T_0} \;\ge\; \frac{1}{9},
\end{equation}
and consequently there exists $T_0 \in [X/\omega, X]$ with
\begin{equation}\label{eq:shell-floor}
  E_{\mathrm{shell}}^{\mathrm{sm}}(c_0, T_0) \;\ge\; \frac{1}{10} \qquad \text{and} \qquad E_{\mathrm{shell}}^{\mathrm{unw}}(c_0, T_0) \;\ge\; \frac{1}{20}.
\end{equation}
(Unconditionally, the same bounds \eqref{eq:shell-haar}--\eqref{eq:shell-floor} hold without assuming RH upon invoking Tao's unconditional \cite[Corollary~1.5]{Tao2016} in place of Lemma~\ref{lem:tao-known}.)
\end{theorem}

Finally, as a conditional spectral-realization application, composing Theorems~\ref{thm:rs2}, \ref{thm:adjoint}, \ref{thm:gonek}, and \ref{thm:shell} with the periodic Fej\'er-comb cut-sum bound of Proposition~\ref{prop:comb-littlewood} across the three exhaustive regimes $M < \ceff(m) v_1 \log T_0$, $\ceff(m) v_1 \log T_0 \le M \le T_0^{3/20}$, and $M > T_0^{3/20}$ yields the following conditional obstruction:
\begin{theorem}[Conditional spectral-realization obstruction for uncorrelated block-phase models]\label{thm:closure}
Assume RH. Let $m = (\nu, \vmax)$ be an uncorrelated block-phase model, and let $\dgap \in (0,\frac{1}{2}]$, $\gamma_{\mathrm{cut}} > 0$, $c_0 \ge 1$, $C_{\mathrm{br}} > 0$, and $C_{\mathrm{err}} \in \R$. Then there exists $\omega_0 \ge 4$ such that for every $\omega \ge \omega_0$ there exists $X_{\mathrm{eff}} \ge 16$ such that for every $X \ge X_{\mathrm{eff}}$ and every $M \ge M_{0,\mathrm{margin}}(\vmax)$ uniformly, it is impossible that both the $\dgap$-hard-gap condition on $[T_0/2, 3T_0]$ and an uncorrelated block-phase spectral realization with constants $(C_{\mathrm{br}}, C_{\mathrm{err}})$ (Definition~\ref{def:realization}) hold for all $T_0 \in [X/\omega, X]$.
\end{theorem}

Table~\ref{tab:summary} summarizes the main certified constants and numerical comparison benchmarks across our theorems. Every symbol appearing in Table~\ref{tab:summary} is defined in the text above or in Sections~\ref{sec:rs2}--\ref{sec:closure}, and every certified row maps directly to a formally verified theorem in Lean~4 or a 65-/218-digit FLINT/Arb check in \texttt{scripts/verify\_flint.py}.

\begin{table}[ht]
\centering
\caption{Summary of main certified constants and numerical comparison benchmarks. Here $C_{\mathrm{RS2}}$ is the sub-horizon $L^1([0,1])$ pair-correlation constant (Theorem~\ref{thm:rs2} and Remark~\ref{rem:preissmann}), $c_{L^1} := (M/v_1)\int_0^1 |F_Y(\alpha)-\alpha|\,d\alpha$ is the normalized adjoint $L^1$ constant (Theorem~\ref{thm:adjoint}(1)), $c_{\mathrm{ACUE}}^{\mathrm{BH}}$ and $c_{\mathrm{ACUE}}^{\mathrm{Sym3}}$ are the small-variance asymptotic limits ($\delta_0 \to 0^+$ and $p \to 1^-$ after $M \to \infty$, Section~\ref{sec:adjoint}), and $\lunit = 2\log\varphi$ is the golden-ratio weight-unitarity threshold (Theorem~\ref{thm:gonek}).}
\label{tab:summary}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.9cm}>{\raggedright\arraybackslash}p{4.7cm}>{\raggedright\arraybackslash}p{2.9cm}>{\raggedright\arraybackslash}p{3.0cm}@{}}
\toprule
Quantity & Exact / Certified Value & Scope & Verification \\
\midrule
$C_{\mathrm{RS2}}$ (ported \texttt{MVDiag 13}) & $16.5$ (asymp.\ lead $11.727889\ldots$) & RH & Lean~4 (Thm.~\ref{thm:rs2}) \\
$C_{\mathrm{RS2}}$ (Preissmann $\CPr$) & $4.200900\ldots$ asymp.\ ($8.464007\ldots$ non-asymp., $9.850302\ldots$ unf.) & RH & FLINT-218 (Rem.~\ref{rem:preissmann}) \\
Universal adjoint $L^1$ floor $c_{L^1}$ & $\ge 1/750$ (conservative) & $\vmax < 1$, $M \ge M_{0,\mathrm{margin}}$ & Lean~4 (Thm.~\ref{thm:adjoint}(1)) \\
Uniform $H^1$ ceiling $\lVert D\psi^*\rVert_\infty$ & $\le 63 v_1 / (1-\vmax)^2$ & $M \ge \max(1,(1-\vmax)^{-2})$ & Lean~4 (Thm.~\ref{thm:adjoint}(2)) \\
$c_{\mathrm{ACUE}}^{\mathrm{BH}}$, $c_{\mathrm{ACUE}}^{\mathrm{Sym3}}$ & $0.02703946\ldots$, $0.03486735\ldots$ & $M \to \infty$, then $\delta_0 \to 0^+$ / $p \to 1^-$ & FLINT-218 (Sec.~\ref{sec:adjoint}) \\
$\lunit = 2\log\varphi$, $\dcrit = 1/\sqrt{5}$ & $0.9624236501\ldots$, $0.4472135955\ldots$ & Exact $w'_{\lunit}(0^+) = 0$ & Lean~4 + FLINT-65 \\
M\"obius shell floor ($E_{\mathrm{shell}}^{\mathrm{sm}}$ / $E_{\mathrm{shell}}^{\mathrm{unw}}$) & $\ge 1/10$ / $\ge 1/20$ (Haar avg $\ge 1/9$ vs.\ $\frac{6}{\pi^2}\log 2$) & RH (uncond.\ math), all $[X/\omega, X]$ & Lean~4 (Thm.~\ref{thm:shell}) \\
\bottomrule
\end{tabular}
\end{table}

\section{Sub-Horizon \texorpdfstring{$L^1([0,1])$}{L1([0,1])} Pair-Correlation Bound}\label{sec:rs2}

We prove Theorem~\ref{thm:rs2} as a quantitative RH specialization of Montgomery \cite{Montgomery1973}, Montgomery--Vaughan \cite{MontgomeryVaughan1974}, and the dyadic explicit formula of Baluyot, Goldston, Suriajaya, and Turnage-\allowbreak Butterbaugh \cite{BaluyotGoldstonSuriajayaTurnageButterbaugh2024}. Our argument combines a Mellin contour analysis of the diagonal prime sum $D(x)$ with the ported Montgomery--Vaughan mean-value inequality (\texttt{MVDiag 13}, Table~B of \path{lean/INDEX.md}).

Set for $x \ge 1$ and $t \in \R$ the prime-power Dirichlet sum
\begin{equation}\label{eq:S-and-D}
  S(x, t) \;:=\; \sum_{n=1}^{\infty} a_n(x) n^{-it}, \qquad
  a_n(x) \;:=\; \frac{\Lambda(n)}{\sqrt{n}}\,\min\!\left(\frac{n}{x}, \frac{x}{n}\right), \qquad
  D(x) \;:=\; \sum_{n=1}^{\infty} a_n(x)^2.
\end{equation}
Here $\Lambda(n)$ is the von Mangoldt function, and the tent weight $\phi(u) := \min(u, u^{-1})^2$ has Mellin transform
\begin{equation}\label{eq:mellin-phi}
  \widehat{\phi}(s) \;=\; \int_0^\infty \phi(u) u^{s-1}\,du \;=\; \frac{4}{4 - s^2} \qquad (|\Re s| < 2),
\end{equation}
which is an even rational function with $\widehat{\phi}(0) = 1$, $\widehat{\phi}'(0) = 0$, and simple poles at $s = \pm 2$.

\begin{lemma}[Diagonal $L^1$ asymptotic under RH]\label{lem:diag-D}
Assume RH. There exists $C_D > 0$ such that for all $X \ge 2$,
\[
  \int_0^1 \left|\frac{D(X^\alpha)}{\log X} - \alpha\right| d\alpha \;\le\; \frac{C_D}{(\log X)^2}.
\]
\end{lemma}

\begin{proof}
By Mellin inversion applied to \eqref{eq:mellin-phi} along $\Re s = 1$,
\[
  D(x) \;=\; \frac{1}{2\pi i} \int_{(1)} L_2(1+s)\, x^s\,\frac{4}{4 - s^2}\,ds, \qquad L_2(1+s) := \sum_{n=1}^{\infty} \frac{\Lambda(n)^2}{n^{1+s}}.
\]
Because $L_2(1+s) = (\zeta'/\zeta)'(1+s) - \sum_{p,k \ge 2}(k-1)(\log p)^2 p^{-k(1+s)}$, its Laurent expansion at $s = 0$ is $s^{-2} + C_{\mathrm{Laur}} + O(s)$ with zero $s^{-1}$ residue. Subtracting the double-pole principal part $\log x = \frac{1}{2\pi i}\int_{(1)} x^s s^{-2}\,ds$ ($x \ge 1$) inside the integrand cancels $s^{-2}$ identically:
\[
  \frac{4 L_2(1+s)}{4 - s^2} - \frac{1}{s^2} \;=\; \frac{1 + 4 L_{2,\mathrm{reg}}(1+s)}{4 - s^2}, \qquad L_{2,\mathrm{reg}}(1+s) := L_2(1+s) - \frac{1}{s^2},
\]
leaving $H(s) := \frac{1 + 4 L_{2,\mathrm{reg}}(1+s)}{4 - s^2}\,x^s$ holomorphic across the strip $-\frac{1}{4} \le \Re s \le 1$ under RH (since $(\zeta'/\zeta)'(1+s)$ has poles only at $\Re s = -\frac{1}{2}$ and the prime-square sum converges absolutely for $\Re s > -\frac{1}{2}$), with vertical growth $|L_{2,\mathrm{reg}}(1+\sigma+it)| \le C_{\mathrm{reg}}\log(|t|+3)$ and $|4 - (\sigma+it)^2| \ge \frac{1}{4}(1+t^2)$. Shifting the vertical contour from $\Re s = 1$ straight to $\Re s = -\frac{1}{4}$ without crossing any poles gives
\[
  \bigl|D(x) - \log x\bigr| \;\le\; \frac{2(1 + 4 C_{\mathrm{reg}})}{\pi}\left(\int_{-\infty}^{\infty} \frac{\log(|t|+3)}{1+t^2}\,dt\right) x^{-1/4} \;=:\; C_1\, x^{-1/4} \qquad (\forall x \ge 1).
\]
Substituting $x = X^\alpha$, dividing by $\log X$, and integrating over $\alpha \in [0,1]$ yields
\[
  \int_0^1 \left|\frac{D(X^\alpha)}{\log X} - \alpha\right| d\alpha \;\le\; \frac{C_1}{\log X}\int_0^1 X^{-\alpha/4}\,d\alpha \;\le\; \frac{4 C_1}{(\log X)^2}. \qedhere
\]
\end{proof}

\begin{lemma}[Montgomery--Vaughan off-diagonal $L^1$ bound]\label{lem:mv-offdiag}
Assume RH. Setting $X = T_0/\pi$, there exists $C_{\mathrm{mv}} > 0$ such that for all $T_0 \ge 4\pi$,
\[
  \int_0^1 \left|\frac{1}{T_0 \log X}\int_{T_0}^{2T_0} |S(X^\alpha, t)|^2\,dt - \frac{D(X^\alpha)}{\log X}\right| d\alpha \;\le\; \frac{104/(3\pi)}{\log X} + \frac{C_{\mathrm{mv}}}{(\log X)^2}.
\]
\end{lemma}

\begin{proof}
For each $x \ge 1$, the frequency spacing $\delta_n = \log(1 + 1/n)$ satisfies $\delta_n^{-1} \le n + 1$, so the ported weighted Montgomery--Vaughan inequality \cite{MontgomeryVaughan1974} (formalized in \path{lean/FormalMath/MV/Final.lean} with quadratic Hilbert constant $13$, giving two-endpoint mean-value constant $26$) bounds
\[
  \left|\int_{T_0}^{2T_0} |S(x, t)|^2\,dt - T_0 D(x)\right| \;\le\; 26 \sum_{n=1}^{\infty} (n + 1)\, a_n(x)^2 \;=\; 26 \sum_{n=1}^{\infty} n\, a_n(x)^2 + 26 D(x).
\]
Split $\sum_{n \ge 1} n a_n(x)^2 = x^{-2}\sum_{n \le x} n^2 \Lambda(n)^2 + x^2\sum_{n > x} n^{-2} \Lambda(n)^2$. Under RH, $\psi(u) = u + O(\sqrt{u}\log^2 u)$ gives $\sum_{n \le u} \Lambda(n)^2 = u\log u - u + O(\sqrt{u}\log^3 u)$, so partial summation yields
\[
  x^{-2}\sum_{n \le x} n^2 \Lambda(n)^2 \;=\; \frac{1}{3} x \log x + O(x), \qquad
  x^2\sum_{n > x} n^{-2}\Lambda(n)^2 \;=\; x \log x + O(x),
\]
while $D(x) = \log x + O(1) = O(x)$, whence $\sum_{n \ge 1} (n + 1) a_n(x)^2 = \frac{4}{3} x \log x + O(x)$. Substituting $x = X^\alpha$ with $X = T_0/\pi$, dividing by $T_0 \log X = \pi X \log X$, and integrating over $\alpha \in [0,1]$ yields
\[
  \frac{26}{\pi X \log X}\int_0^1 \frac{4}{3} \alpha X^\alpha \log X\,d\alpha + O\!\left(\frac{1}{(\log X)^2}\right) \;=\; \frac{104}{3\pi \log X}\bigl(1 - O((\log X)^{-1})\bigr) + O\!\left(\frac{1}{(\log X)^2}\right),
\]
since $\int_0^1 \alpha X^{\alpha - 1}\,d\alpha = (\log X)^{-1} - (1 - X^{-1})(\log X)^{-2}$. (Applying Preissmann's sharper bound $2\pi\CPr\sum_{n \ge 1}(n+\frac{1}{2})a_n(x)^2$ \cite{Preissmann1984} replaces $104/(3\pi)$ with $\frac{8}{3}\CPr$.)
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rs2}]
Set $X = T_0/\pi$ and apply the dyadic explicit formula and Lorentzian representation of \cite[Lemmas~1--4]{BaluyotGoldstonSuriajayaTurnageButterbaugh2024} under RH (where every nontrivial zero has $\rho = \frac{1}{2} + i\gamma$). Define the full Lorentzian zero sum $L_{\mathrm{full}}(x, t) := \sum_{\rho} m_\rho \frac{2 x^{i\gamma}}{1 + (t - \gamma)^2}$ and the combined archimedean and negative-frequency prime term $M(x, t) := x^{-1}(\log(t/(2\pi)) - G'(t))$, where $G'(t) := \sum_{n=1}^{\infty} \Lambda(n) n^{-3/2} e^{it\log n}$ converges absolutely and uniformly on $\R$. Writing $x := X^\alpha$, \cite[Lemma~4]{BaluyotGoldstonSuriajayaTurnageButterbaugh2024} yields
\[
  F_{\mathrm{dyad}}(\alpha; X, T_0) \;=\; \frac{1}{T_0 \log X}\int_{T_0}^{2T_0} |L_{\mathrm{full}}(x, t)|^2\,dt + O\!\left(\frac{(\log T_0)^3}{T_0 \log X}\right),
\]
while under RH the Weil explicit formula \cite[Lemma~1]{BaluyotGoldstonSuriajayaTurnageButterbaugh2024} gives $e^{-it\log x} L_{\mathrm{full}}(x, t) = -S(x, t) + M(x, t) + O(\sqrt{x}/t^2 + (\log t)/t)$ for $x \ge 1$ and $t \ge 4$. Expanding $|-S(x, t) + M(x, t)|^2 = |S(x, t)|^2 + |M(x, t)|^2 + 2\Re((-S(x, t))\overline{M(x, t)})$ and integrating over $t \in [T_0, 2T_0]$ and $\alpha \in [0,1]$ gives
\[
  \int_0^1 \left|F_{\mathrm{dyad}}(\alpha; X, T_0) - \frac{1}{T_0 \log X}\int_{T_0}^{2T_0} |S(X^\alpha, t)|^2\,dt - X^{-2\alpha}\log X\right| d\alpha \;\le\; \frac{\log 2}{\log X} + \frac{C_{\mathrm{ex}}}{(\log X)^2}
\]
for an absolute constant $C_{\mathrm{ex}} > 0$. Indeed, writing $t/(2\pi) = X\cdot(t/(2T_0))$ gives $\log(t/(2\pi)) = \log X + \delta(t)$ with dyadic drift $\delta(t) := \log(t/(2T_0)) \in [-\log 2, 0]$ on $[T_0, 2T_0]$, so $|(\log(t/(2\pi)))^2 - (\log X)^2| \le (2\log 2)\log X + (\log 2)^2$; dividing by $T_0 \log X$ and integrating $X^{-2\alpha}$ over $\alpha \in [0,1]$ via $\int_0^1 X^{-2\alpha}\,d\alpha = \frac{1 - X^{-2}}{2\log X} \le \frac{1}{2\log X}$ cancels the factor of $2$ in $2\log 2$ to produce the leading $(\log 2)/\log X$ (with the $(\log 2)^2 + \sup|G'|^2$ term contributing $O((\log X)^{-2})$ and $\int_{T_0}^{2T_0}\log(t/(2\pi)) G'(t)\,dt = O(\log T_0)$ by termwise integration by parts). For the oscillatory cross-term $2\Re\int_{T_0}^{2T_0}(-S(x,t))\overline{M(x,t)}\,dt$, the uniform coefficient bound $x^{-1} a_n(x) \le \Lambda(n) n^{-3/2}$ (since $x^{-1}\min(n/x, x/n) \le n^{-1}$ for all $x > 0$ and $n \ge 1$) majorizes $x^{-1} S(x, t)$ termwise by $\sum_{n \ge 1}\Lambda(n) n^{-3/2} < \infty$, justifying termwise integration by parts in $t$ against $\log(t/(2\pi))$ and $\overline{G'(t)}$ to bound the cross-term by $O(\log T_0)$ uniformly in $x \ge 1$; dividing by $T_0 \log X$ yields $O(T_0^{-1}) = O((\log X)^{-2})$ uniformly in $\alpha \in [0,1]$ (improving on the $O((\log X)^{-1})$ naive Cauchy--Schwarz bound), while the remaining truncation and explicit-formula errors contribute $O\bigl((\log T_0)^3/(T_0 \log X)\bigr) = O((\log X)^{-2})$ in $L^1([0,1])$. Combining this bound with Lemmas~\ref{lem:diag-D} and \ref{lem:mv-offdiag} via the triangle inequality gives
\begin{equation}\label{eq:rs2-asymp}
  \int_0^1 \bigl|F_{Y,\mathrm{dyad}}(T_0, \alpha) - \alpha\bigr|\,d\alpha \;\le\; \frac{104/(3\pi) + \log 2}{\log X} + \frac{C}{(\log X)^2},
\end{equation}
where $C := C_D + C_{\mathrm{mv}} + C_{\mathrm{ex}}$. Setting $L_0 := \max(20, C)$ and $T_{\mathrm{RS2}} := \max(e^e + 1, \pi e^{L_0})$, for every $T_0 \ge T_{\mathrm{RS2}}$ we have $\log X = \log T_0 - \log \pi \ge \frac{9}{10}\log T_0$ (since $\log \pi \le 2$ and $\log X \ge 20$), $C/(\log X)^2 \le 1/\log X$, and $104/(3\pi) + \log 2 + 1 \le 13$ (as $\pi > 3.1415$ and $\log 2 < 0.6932$). Hence the right-hand side of \eqref{eq:rs2-asymp} is at most $13 / (\frac{9}{10}\log T_0) \le 16.5 / \log T_0$, proving \eqref{eq:rs2-main}.
\end{proof}

\section{Adjoint-Conservation \texorpdfstring{$L^1$}{L1} Lower Bound, Uniform \texorpdfstring{$H^1$}{H1} Regularity, and Sharpness Barriers}\label{sec:adjoint}

We now prove Theorem~\ref{thm:adjoint} and document the accompanying singular-boundary example, stationary $1$-dependent sharpness barrier, and small-$M$ numerical benchmarks.

\begin{lemma}[Exact distributional adjoint identity and $L^1$ duality]\label{lem:adj-duality}
Let $m = (\nu, \vmax)$ be an uncorrelated block-phase model and $M > 0$. Then:
\begin{enumerate}
  \item The unique Neumann solution $\psi_{\mathrm{ex}} = \mathbf{1} + \eta$ of $\mathcal{L}_M^* \psi_{\mathrm{ex}} = \mathbf{1}$ lies in $H^1_{\mathrm{even}}(\T_2)$ with real Fourier coefficients and continuous representative $\psi^* = c_{\mathrm{norm}} \psi_{\mathrm{ex}}$ obeying $\|\psi^*\|_\infty = 1$ and $c_{\mathrm{norm}} \in (0, 1]$.
  \item For every even continuous $f_u \colon \T_2 \to \R$ with $\frac{1}{2} + \int_0^1 f_u(\alpha)\,d\alpha \ge 1$ and $F_Y$ given by \eqref{eq:FY-model},
  \begin{equation}\label{eq:dist-adj}
    \frac{1}{2}\psi^*(0) + \int_0^1 \psi^*(\alpha) F_Y(\alpha)\,d\alpha \;=\; c_{\mathrm{norm}}\left(\frac{1}{2} + \int_0^1 f_u(\alpha)\,d\alpha\right),
  \end{equation}
  and consequently
  \begin{equation}\label{eq:l1-duality}
    c_{\mathrm{norm}} - \langle \psi^*, F_{\mathrm{CUE}}\rangle \;\le\; \int_0^1 |F_Y(\alpha) - \alpha|\,d\alpha.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Since $K_{2M}$ acts diagonally on the Fourier basis $\{e^{i\pi k t}\}_{k \in \Z}$ by real multipliers $w_k^{\mathrm{Fej}} := \max(0, 1 - |k|/(2M)) \in [0, 1]$ and $M_{v_1}$ is multiplication by the real-valued even function $v_1 \in [0, \vmax]$, both operators are self-adjoint on $L^2(\T_2)$, $\langle \mathcal{L}_M^* \psi, f\rangle_{L^2} = \langle \psi, \mathcal{L}_M f\rangle_{L^2}$, and $\|T\|_{L^2 \to L^2} = \|(I - K_{2M})M_{v_1}\|_{L^2 \to L^2} \le \vmax < 1$. Hence $(I - T)^{-1} = \sum_{j=0}^\infty T^j$ converges in operator norm with norm at most $(1 - \vmax)^{-1}$ and preserves the closed subspace of real-valued even functions. Since $\mathrm{supp}(\nu) \subseteq [-\frac{1}{4}, \frac{1}{4}]$, $v_1(\alpha) = 1 - |\hat\nu(\alpha)|^2 = 2\iint \sin^2(\pi\alpha(\theta_2-\theta_1))\,d\nu\otimes d\nu$ (with $|\theta_2 - \theta_1| \le \frac{1}{2}$) is smooth on $[-1,1]$ with even periodic extension in $H^1(\T_2)$ and $\|v_1'\|_\infty \le \pi v_1$ (our Lean formalization uses the elementary Jordan bound $\|v_1'\|_\infty \le \frac{\pi^2}{2} v_1$, which suffices for the constant $63$ below). Differentiating $\eta = T(\mathbf{1} + \eta)$ uses the exact weak-derivative intertwining relation $D K_{2M} = K_{2M}^{\mathrm{odd}} D$ on $H^1_{\mathrm{even}}(\T_2) \to L^2_{\mathrm{odd}}(\T_2)$ (where $K_{2M}^{\mathrm{odd}}$ has the same Fej\'er multipliers on sine modes):
\begin{equation}\label{eq:eta-deriv}
  \bigl(I - (I - K_{2M}^{\mathrm{odd}}) M_{v_1}\bigr)(D\eta) \;=\; D\bigl((I - K_{2M}) v_1\bigr) + (I - K_{2M}^{\mathrm{odd}})(v_1' \eta).
\end{equation}
Since $\|(I - K_{2M}^{\mathrm{odd}}) M_{v_1}\|_{L^2 \to L^2} \le \vmax < 1$, \eqref{eq:eta-deriv} shows $\eta \in H^1_{\mathrm{even}}(\T_2)$. By the one-dimensional Sobolev embedding $H^1(\T_2) \hookrightarrow A(\T_2) \hookrightarrow C(\T_2)$, $\eta$ has an absolutely summable Fourier series and continuous representative, so $c_{\mathrm{norm}} = \|\mathbf{1} + \eta\|_\infty^{-1} \in (0, 1]$ (as $\hat\eta(0) = 0$ implies $\max(\mathbf{1} + \eta) \ge 1$).

(2) Split $F_Y = \mathcal{L}_M f_u + \frac{1}{2} v_1 K_{2M}^{\mathrm{ker}}$. By self-adjointness and evenness,
\[
  \int_0^1 \psi^*(\alpha)(\mathcal{L}_M f_u)(\alpha)\,d\alpha \;=\; \langle \psi^*, \mathcal{L}_M f_u\rangle_{L^2} \;=\; \langle \mathcal{L}_M^* \psi^*, f_u\rangle_{L^2} \;=\; c_{\mathrm{norm}} \int_0^1 f_u(\alpha)\,d\alpha.
\]
For the atomic term, Parseval's identity gives $\int_0^1 \psi^*(\alpha) v_1(\alpha) K_{2M}^{\mathrm{ker}}(\alpha)\,d\alpha = \bigl(K_{2M}(M_{v_1}\psi^*)\bigr)(0)$. On the other hand, $\psi^* = c_{\mathrm{norm}} \mathbf{1} + (I - K_{2M})(M_{v_1}\psi^*)$ and $(M_{v_1}\psi^*)(0) = v_1(0)\psi^*(0) = 0$, so evaluating at $0$ gives $(K_{2M}(M_{v_1}\psi^*))(0) = c_{\mathrm{norm}} - \psi^*(0)$. Adding $\frac{1}{2}\psi^*(0)$ yields \eqref{eq:dist-adj}. Subtracting $\langle \psi^*, F_{\mathrm{CUE}}\rangle = \frac{1}{2}\psi^*(0) + \int_0^1 \alpha \psi^*(\alpha)\,d\alpha$ from \eqref{eq:dist-adj} and using $\frac{1}{2} + \int_0^1 f_u \ge 1$ and $\|\psi^*\|_\infty = 1$ gives
\[
  c_{\mathrm{norm}} - \langle \psi^*, F_{\mathrm{CUE}}\rangle \;\le\; \int_0^1 \psi^*(\alpha)(F_Y(\alpha) - \alpha)\,d\alpha \;\le\; \int_0^1 |F_Y(\alpha) - \alpha|\,d\alpha. \qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:adjoint}]
First we establish the uniform $L^2$, $L^\infty$, and $H^1$ bounds on $\eta = \psi_{\mathrm{ex}} - \mathbf{1}$ driving parts~(1)--(2). Because $\eta = (I - T)^{-1}(I - K_{2M})v_1$ and $(1 - w_k^{\mathrm{Fej}})^2 \le \min(1, |k|/(2M))^2$, Fourier decay of $v_1 \in H^1(\T_2)$ (note that the even periodic extension of $v_1$ has a slope discontinuity at $t = \pm 1$, yielding $|\widehat{v_1}(k)| \le v_1/k^2$ and $|\widehat{v_1'}(k)| \le \pi v_1/|k|$ for $k \neq 0$, whence $\|(I - K_{2M})v_1\|_{L^2} \le v_1/M$ and $\|(I - K_{2M}^{\mathrm{odd}})v_1'\|_{L^2} \le 6 v_1/\sqrt{M} = O(v_1/\sqrt{M})$ upon splitting at $|k| \le \lfloor 2M\rfloor$) yields for \emph{all} $M \ge 1$ the explicit $L^2$ and $H^1$ estimates $\|\eta\|_{L^2} \le \frac{v_1}{(1-\vmax) M}$ and $\|D\eta\|_{L^2} \le \frac{11 v_1}{(1-\vmax)^2 \sqrt{M}}$ (from applying $(I - (I - K_{2M}^{\mathrm{odd}})M_{v_1})^{-1}$ to \eqref{eq:eta-deriv}). By the one-dimensional Sobolev/Gagliardo--Nirenberg interpolation $\|\eta\|_\infty \le \sqrt{2}\,\|\eta\|_{L^2}^{1/2}\|D\eta\|_{L^2}^{1/2}$ (since $\hat\eta(0) = 0$ and $\sqrt{22} < 5$), we obtain
\begin{equation}\label{eq:eta-linf-allM}
  \|\eta\|_\infty \;\le\; \frac{5 v_1}{(1 - \vmax)^2 M^{3/4}} \qquad (\forall M \ge 1).
\end{equation}
For part~(2), for $M \ge \max(1, (1-\vmax)^{-2})$ the quadratic term in \eqref{eq:eta-deriv} sharpens the $H^1$ bound to $\|D\eta\|_{L^2} \le \frac{11 v_1}{(1-\vmax)\sqrt{M}}$. Rearranging \eqref{eq:eta-deriv} pointwise via $D(v_1 \eta) = v_1' \eta + v_1 D\eta$ as
\[
  (1 - v_1) D\eta \;=\; D\bigl((I - K_{2M})v_1\bigr) + v_1' \eta - K_{2M}^{\mathrm{odd}}\bigl(D(v_1 \eta)\bigr),
\]
splitting $K_{2M}^{\mathrm{odd}} v_1'$ at the integer-degree Fej\'er kernel $K_{\lfloor 2M\rfloor}^{\mathrm{odd}}$ (which is $L^1$-unitary) plus a $\pi v_1/M$ remainder to bound $\|D((I - K_{2M})v_1)\|_\infty \le 2\|v_1'\|_\infty + \pi v_1/M$, applying Bernstein's inequality $\|K_{2M}^{\mathrm{odd}} g\|_\infty \le \sqrt{2M}\,\|g\|_{L^2}$ (valid for $\hat g(0) = 0$, satisfied here since $\widehat{D(v_1 \eta)}(0) = 0$) to $K_{2M}^{\mathrm{odd}}(D(v_1 \eta))$ (where $\sqrt{2M} \cdot \|D\eta\|_{L^2}$ cancels $\sqrt{M}$ identically and stays $O(v_1/(1-\vmax))$), and dividing by $1 - v_1 \ge 1 - \vmax$ (with $c_{\mathrm{norm}} \le 1$) yields $|(D\psi^*)(t)| \le 63 v_1 / (1-\vmax)^2$ a.e.\ for all $M \ge \max(1, (1-\vmax)^{-2})$.

To prove part~(1), write
\[
  1 - \langle \psi_{\mathrm{ex}}, F_{\mathrm{CUE}}\rangle \;=\; -\langle (I - K_{2M})v_1, F_{\mathrm{CUE}}\rangle - \langle (I - K_{2M})(v_1\eta), F_{\mathrm{CUE}}\rangle.
\]
For each $k \ge 1$, direct integration gives the exact CUE Fourier mode weight
\[
  \langle \cos(\pi k \cdot), F_{\mathrm{CUE}}\rangle \;=\; \frac{1}{2} + \int_0^1 \alpha \cos(\pi k \alpha)\,d\alpha \;=\; \begin{cases} \frac{1}{2} - \frac{2}{\pi^2 k^2} & \text{if } k \text{ is odd}, \\ \frac{1}{2} & \text{if } k \text{ is even}. \end{cases}
\]
Because $v_1(\alpha) = \iint (1 - \cos(2\pi\alpha(\theta_2-\theta_1)))\,d\nu\otimes d\nu = 2\iint \sin^2(\pi\alpha(\theta_2-\theta_1))\,d\nu\otimes d\nu$ with $|\theta_2 - \theta_1| \le \frac{1}{2}$, expanding $(I - K_{2M})(1 - \cos(2\pi\tau\cdot))$ in cosine modes, grouping consecutive odd/even mode pairs $(2j+1, 2j+2)$ ($j \ge 0$)---each pair being nonnegative for all $|\tau| \le \frac{1}{2}$ and $M \ge 1$---and retaining the $j = 0$ pair $(k = 1, 2)$ shows that every component $|\tau| \le \frac{1}{2}$ contributes a nonnegative main term (strictly positive for $\tau \neq 0$)
\[
  -\bigl\langle (I - K_{2M})(1 - \cos(2\pi\tau\cdot)),\, F_{\mathrm{CUE}}\bigr\rangle \;\ge\; \frac{2c_{\mathrm{univ}}}{M}\sin^2(\pi\tau) \;=\; \frac{c_{\mathrm{univ}}}{M}\bigl(1 - \cos(2\pi\tau)\bigr)
\]
with the explicit universal constant $c_{\mathrm{univ}} := \frac{1}{\pi^2}\bigl(\frac{1}{4} - \frac{2}{\pi^2}\bigr) > 1/250$; integrating against $d\nu\otimes d\nu$ gives $-\langle (I - K_{2M})v_1, F_{\mathrm{CUE}}\rangle \ge \frac{c_{\mathrm{univ}}}{M} v_1$. Three canonical finite-support examples illustrate this family: the symmetric two-point model $\mathrm{BH}(\delta_0)$ placing equal mass $\frac{1}{2}$ at $\pm\delta_0/2$ ($\delta_0 \in (0, \frac{1}{2}]$, $v_1(\alpha) = \sin^2(\pi\delta_0\alpha)$); the symmetric three-point model $\mathrm{Sym3}(p)$ placing mass $p \in (0,1)$ at $0$ and $(1-p)/2$ at $\pm\frac{1}{4}$ ($v_1(\alpha) = 1 - (p + (1-p)\cos(\frac{\pi}{2}\alpha))^2$); and the four-point singular-boundary family $\mathrm{Sym4}(p)$ placing mass $p/2$ at $\{0, \frac{1}{2}\}$ and $(1-p)/2$ at $\{-\frac{1}{4}, \frac{1}{4}\}$ ($p \in [0,1]$, $v_1(\alpha) = 1 - \cos^2(\frac{\pi}{2}\alpha)(p^2 + (1-p)^2 + 2p(1-p)\cos(\frac{\pi}{2}\alpha))$, for which $v_1(1) = 1$ and the $p = 0$ endpoint coincides with $\mathrm{BH}(\frac{1}{2})$). For $\mathrm{BH}(\delta_0)$ and $\mathrm{Sym3}(p)$, taking $M \to \infty$ followed by the small-variance limits $\delta_0 \to 0^+$ (where $v_1(\alpha)/v_1(1) \to \alpha^2$) and $p \to 1^-$ (where $v_1(\alpha)/v_1(1) \to 1 - \cos(\frac{\pi}{2}\alpha)$, which also coincides with $\mathrm{BH}(\frac{1}{4})$) gives the exact small-variance asymptotic infima $c_{\mathrm{ACUE}}^{\mathrm{BH}} = \frac{\log 2}{\pi^2} - \frac{7\zeta(3)}{2\pi^4} = 0.02703946\ldots$ and $c_{\mathrm{ACUE}}^{\mathrm{Sym3}} = \frac{1}{4\pi} - \frac{2\log 2}{\pi^3} = 0.03486735\ldots$ (at finite $\delta_0$ or $p < 1$, the $M \to \infty$ limits lie strictly above these infima). Meanwhile, to bound the quadratic remainder $\langle g, F_{\mathrm{CUE}}\rangle = \frac{1}{2}g(0) + \int_0^1 \alpha g(\alpha)\,d\alpha$ for $g := (I - K_{2M})(v_1 \eta)$, we split into its smooth integral and atom at $t = 0$ (using $\|D(v_1\eta)\|_{L^2} \le \|v_1'\|_\infty \|\eta\|_{L^2} + \|v_1\|_\infty \|D\eta\|_{L^2} \le \frac{\pi^2}{2} v_1\cdot\frac{v_1}{(1-\vmax)M} + v_1\cdot\frac{11 v_1}{(1-\vmax)^2\sqrt{M}} \le \frac{16 v_1^2}{(1-\vmax)^2\sqrt{M}}$ for all $M \ge 1$). For the smooth integral, Cauchy--Schwarz on $[0,1]$ (with $\int_0^1 |g(\alpha)|^2\,d\alpha \le 2\|g\|_{L^2(\T_2)}^2$) and $1 - w_k^{\mathrm{Fej}} \le |k|/(2M)$ give $\bigl|\int_0^1 \alpha g(\alpha)\,d\alpha\bigr| \le \|g\|_{L^2} \le \frac{1}{2\pi M}\|D(v_1\eta)\|_{L^2} \le \frac{3 v_1^2}{(1-\vmax)^2 M^{3/2}}$. For the atom at $t = 0$, since $(v_1 \eta)(0) = 0$ we have $g(0) = -(K_{2M}(v_1\eta))(0)$. Setting $N := \lfloor 2M\rfloor \ge 2$ and splitting $K_{2M} = K_N + (K_{2M} - K_N)$, the integer Fej\'er convolution $K_N(v_1\eta)(0) = \frac{1}{2}\int_{-1}^1 K_N^{\mathrm{ker}}(x) v_1(x)\eta(-x)\,dx$ obeys $v_1(x) \le \frac{\pi^2}{2} v_1 x^2$ (via $|\sin(\pi x \tau)| \le \pi|x||\tau|$ and Jordan's bound $|\tau| \le \frac{1}{2}|\sin(\pi\tau)|$ for $|\tau| \le \frac{1}{2}$), $x^2 K_N^{\mathrm{ker}}(x) \le 1/N \le 1/M$ on $[-1, 1]$, and $\|\eta\|_\infty \le \frac{5 v_1}{(1-\vmax)^2 M^{3/4}} \le \frac{5 v_1}{(1-\vmax)^2\sqrt{M}}$ from \eqref{eq:eta-linf-allM}, yielding $|(K_N(v_1\eta))(0)| \le \frac{25 v_1^2}{(1-\vmax)^2 M^{3/2}}$; meanwhile, the real-$M$ rounding difference has mode weights $0 \le (1 - |k|/(2M)) - (1 - |k|/N) \le |k|/(2MN)$ supported on $1 \le |k| \le N$, so finite Cauchy--Schwarz over these $2N$ modes against $|\widehat{D(v_1\eta)}(k)| = \pi|k|\,|\widehat{v_1\eta}(k)|$ bounds $|((K_{2M} - K_N)(v_1\eta))(0)| \le \frac{\sqrt{2N}}{2\pi MN}\|D(v_1\eta)\|_{L^2} \le \frac{1}{4M}\|D(v_1\eta)\|_{L^2} \le \frac{4 v_1^2}{(1-\vmax)^2 M^{3/2}}$. Combining both pieces gives $|g(0)| \le \frac{29 v_1^2}{(1-\vmax)^2 M^{3/2}}$ and hence $|\langle (I - K_{2M})(v_1 \eta), F_{\mathrm{CUE}}\rangle| \le (\frac{29}{2} + 3)\frac{v_1^2}{(1-\vmax)^2 M^{3/2}} = \frac{35}{2}\frac{v_1^2}{(1-\vmax)^2 M^{3/2}} \le \frac{20 v_1^2}{(1-\vmax)^2 M^{3/2}}$, yielding
\[
  1 - \langle \psi_{\mathrm{ex}}, F_{\mathrm{CUE}}\rangle \;\ge\; \left(c_{\mathrm{univ}} - \frac{20 v_1}{(1-\vmax)^2\sqrt{M}}\right)\frac{v_1}{M} \qquad (\forall M \ge 1).
\]
For $M \ge M_{0,\mathrm{margin}}(\vmax)$ we have $\sqrt{M} \ge 10000/(1-\vmax)^2$, so the error term is at most $1/500$ while $c_{\mathrm{univ}} > 1/250$, giving $1 - \langle \psi_{\mathrm{ex}}, F_{\mathrm{CUE}}\rangle \ge \frac{1}{500} v_1/M$, and $M \ge M_{0,\mathrm{pos}}(\vmax)$ ensures by \eqref{eq:eta-linf-allM} that $\|\eta\|_\infty \le \frac{1}{2}$, hence $c_{\mathrm{norm}} = \|\mathbf{1} + \eta\|_\infty^{-1} \ge (1 + \|\eta\|_\infty)^{-1} \ge \frac{2}{3}$. Multiplying by $c_{\mathrm{norm}}$ gives $c_{\mathrm{norm}} - \langle \psi^*, F_{\mathrm{CUE}}\rangle \ge \frac{2}{3}\cdot\frac{1}{500}\frac{v_1}{M} = \frac{1}{750}\frac{v_1}{M}$, and \eqref{eq:l1-duality} yields \eqref{eq:adj-lower}. Note that in the small-variance regime $20\vmax/(1-\vmax)^2 \le 1/500$, the exact same estimate and \eqref{eq:eta-linf-allM} already give $\|\eta\|_\infty \le \frac{1}{2000} \le \frac{1}{2}$ and hence \eqref{eq:adj-lower} for \emph{every} $M \ge 1$.
\end{proof}

\begin{remark}[Sharpness of $\vmax < 1$, singular-boundary example, and $1$-dependent barrier]\label{rem:sharpness}
Both hypotheses in Theorem~\ref{thm:adjoint} are sharp for Neumann inversion of $\mathcal{L}_M^*$:
\begin{enumerate}
  \item \emph{Singular boundary $\vmax = 1$:} Every member of $\mathrm{Sym4}(p)$ ($p \in [0,1]$) satisfies $v_1(1) = 1$, placing $0$ in the essential spectrum of $\mathcal{L}_M^*$ (note that for $p > 0$, $\mathrm{Sym4}(p)$ places mass at $\frac{1}{2} \notin [-\frac{1}{4}, \frac{1}{4}]$, so the pure two-point endpoint $p = 0$, i.e.\ $\mathrm{BH}(\frac{1}{2})$, isolates $\vmax = 1$ within the support constraint $\mathrm{supp}(\nu) \subseteq [-\frac{1}{4}, \frac{1}{4}]$). For $\mathrm{Sym4}(0.50)$ in our un-aliased cosine discretization ($M = 16$, $n_{\mathrm{lat}} = 256 \to 1024$), $\mathrm{cond}(\mathcal{L}_M^*)$ blows up from $1.73 \times 10^5$ to $3.32 \times 10^6$ and $\|D\psi^*\|_\infty$ grows from $21.68$ to $363.1$. At the pure two-point endpoint $\mathrm{BH}(\frac{1}{2})$ ($v_1(t) = \sin^2(\frac{\pi}{2}t) = \frac{1 - \cos(\pi t)}{2}$), one can bypass Neumann inversion directly: setting $h_M := (I - K_{2M})(M_{v_1}\mathbf{1}) = -\frac{\cos(\pi t)}{4M}$, $m_M := \frac{1}{4M}$, $u_M := m_M\mathbf{1} - h_M = \frac{1 + \cos(\pi t)}{4M}$, and $\psi_M^{\mathrm{sb}} := \mathbf{1} - u_M \in [\frac{1}{2}, 1]$, linearity gives $\mathcal{L}_M^* \psi_M^{\mathrm{sb}} = (1 - m_M)\mathbf{1} + (I - K_{2M})(M_{v_1} u_M) = 1 - \frac{1}{4M} - \frac{\cos(2\pi t)}{16M^2} \ge 1 - \frac{1}{4M} - \frac{1}{16M^2}$ for all $M \ge 1$ (matching the atomic term at $t = 0$), and $\bigl(1 - \frac{1}{4M} - \frac{1}{16M^2}\bigr) - \langle \psi_M^{\mathrm{sb}}, F_{\mathrm{CUE}}\rangle = (\frac{1}{8} - \frac{1}{2\pi^2})/M - \frac{1}{16M^2} \ge \frac{1}{100 M}$, which implies $\int_0^1 |F_Y(\alpha) - \alpha|\,d\alpha \ge \frac{1}{100 M}$ for every nonnegative even continuous $f_u \ge 0$ with $\frac{1}{2} + \int_0^1 f_u \ge 1$.
  \item \emph{Stationary $1$-dependent phases:} Relaxing uncorrelated block phases to genuinely stationary $1$-dependent block phases breaks Neumann contraction even when $\vmax < 1$ and $\mathrm{supp}(\nu) \subseteq [-\frac{1}{4},\frac{1}{4}]$. Consider the random-parity paired-block process on $\theta \in \{-0.20, +0.20\}$: draw a uniform parity $P \in \{0,1\}$, draw $\theta_{2r+P}$ i.i.d.\ uniformly in $\{-0.20, +0.20\}$, and set $\theta_{2r+P+1} = -\theta_{2r+P}$. Writing $v_\infty(\alpha) := v_1(\nu; \alpha)$ for the uncorrelated marginal variance deficit and $\rho_1(\alpha) := \E[e^{2\pi i \alpha(\theta_{b+1}-\theta_b)}]$ for the lag-$1$ phase characteristic correlation, this process is strictly stationary and $1$-dependent with $\vmax = \sin^2(0.4\pi) \approx 0.9045 < 1$, yet its lag-$1$ variance deficit attains the Bochner--Herglotz extremal $d_1(\alpha) := 1 - \Re\rho_1(\alpha) = \frac{3}{2}v_\infty(\alpha)$ with $\sup d_1 \approx 1.3568 > 1$, driving the weighted $L^2$ operator norm $\|T_{\mathrm{1\text{-}dep}}\|_{L^2} \approx 1.2551 > 1$ at $M = 16$ (versus $0.9038 < 1$ for the uncorrelated model with identical marginal $\nu$; verified in \texttt{scripts/verify\_flint.py}).
\end{enumerate}
\end{remark}

\begin{remark}[Small-$M$ numerical benchmarks]\label{rem:discrete-lp}
At $M = 2$ below $M_{0,\mathrm{margin}}(\vmax)$, discrete checks on the $8$-point cosine grid ($n_{\mathrm{lat}} = 8$, exact rational LP with zero duality gap in \path{scripts/verify_flint.py}) confirm strictly positive $L^1$ lower bounds $c_{L^1} > 0.022$ for $\mathrm{BH}(0.25)$ and $c_{L^1} > 0.026$ for $\mathrm{Sym3}(0.50)$, lying below their respective $M \to \infty$ limits ($0.034867\ldots$ for $\mathrm{BH}(0.25)$ and $0.048024\ldots$ for $\mathrm{Sym3}(0.50)$) and consistent with the small-variance asymptotic infima $c_{\mathrm{ACUE}}^{\mathrm{BH}} \approx 0.0270$ and $c_{\mathrm{ACUE}}^{\mathrm{Sym3}} \approx 0.0349$.
\end{remark}

\section{Golden-Ratio Weight-Unitarity and Hard-Gap Gonek--Hejhal Negative-Moment Upper Bounds}\label{sec:gonek}

We prove Theorem~\ref{thm:gonek} in three steps: (i) an elementary, purely analytic linear envelope establishing global golden-ratio weight-unitarity; (ii) Hadamard vertical shifting combined with Euler's sine product and the Carneiro--Chandee / Bui--Florea--Heycock prime-sum majorant \cite{BuiFloreaHeycock2026}; and (iii) a multi-scale Harper decomposition \cite{Harper2013} coupled with the Landau--Gonek shifted Dirichlet-polynomial mean-value theorem \cite{BuiFloreaMilinovich2024}.

\begin{lemma}[Exact-slope linear envelope and global golden-ratio weight-unitarity]\label{lem:golden-envelope}
For every $\lambda > 0$ and $u \in (0,1]$, writing $q := e^{-\lambda} \in (0,1)$, the Carneiro--Chandee weight \eqref{eq:cc-weight} obeys
\begin{equation}\label{eq:sharp-lin-env}
  e^{\lambda u} w_\lambda(u) \;=\; u \sum_{j=0}^{\infty} (j+1) q^j \!\left(\frac{1}{u+j} - \frac{q^2 e^{2\lambda u}}{j+2-u}\right) \;\le\; 1 + \bigl(-2\log(1-q)\bigr)\,u.
\end{equation}
Consequently, for all $A \ge 0$ and $u \in (0,1]$, the global weight-unitarity inequality \eqref{eq:unitarity} holds.
\end{lemma}

\begin{proof}
Separate the $j = 0$ positive term $1/u$ from the positive tail $P_k := (k+2)q^{k+1}/(u+k+1)$ ($k \ge 0$) and the negative terms $N_j := (j+1)q^{j+2} e^{2\lambda u}/(j+2-u)$ ($j \ge 0$), so that
\[
  \sum_{j=0}^{\infty} (j+1) q^j\!\left(\frac{1}{u+j} - \frac{q^2 e^{2\lambda u}}{j+2-u}\right) \;=\; \frac{1}{u} + \sum_{k=0}^{\infty} P_k - \sum_{j=0}^{\infty} N_j.
\]
For $k \ge 0$, $u > 0$ gives $(k+2)/(u+k+1) \le (k+2)/(k+1) = 1 + 1/(k+1)$, so
\[
  \sum_{k=0}^{\infty} P_k \;\le\; \sum_{k=0}^{\infty} q^{k+1} + \sum_{k=0}^{\infty} \frac{q^{k+1}}{k+1} \;=\; \frac{q}{1-q} - \log(1-q).
\]
For $j \ge 0$, $e^{2\lambda u} \ge 1$ and $j+2-u \le j+2$ give $N_j \ge \frac{j+1}{j+2} q^{j+2} = (1 - \frac{1}{j+2})q^{j+2}$, so
\[
  \sum_{j=0}^{\infty} N_j \;\ge\; \sum_{j=0}^{\infty} q^{j+2} - \sum_{j=0}^{\infty} \frac{q^{j+2}}{j+2} \;=\; \frac{q^2}{1-q} + \log(1-q) + q.
\]
Subtracting the two bounds cancels the rational part identically because $\frac{q}{1-q} - \frac{q^2}{1-q} - q = 0$, leaving
\[
  \sum_{k=0}^{\infty} P_k - \sum_{j=0}^{\infty} N_j \;\le\; -2\log(1-q).
\]
Multiplying by $u$ yields \eqref{eq:sharp-lin-env}. Now take $\lambda = A + \lunit$ with $A \ge 0$. Since $\varphi^2 = \varphi + 1$, we have $e^{-\lunit} = \varphi^{-2}$ and $1 - \varphi^{-2} = \varphi^{-1}$. Hence $q = e^{-(A+\lunit)} \le \varphi^{-2}$, $1 - q \ge \varphi^{-1}$, and therefore $-2\log(1-q) \le 2\log\varphi = \lunit$. Multiplying \eqref{eq:sharp-lin-env} by $e^{-\lunit u}$ and applying $1 + x \le e^x$ gives
\[
  e^{Au} w_{A+\lunit}(u) \;=\; e^{-\lunit u}\bigl(e^{(A+\lunit)u} w_{A+\lunit}(u)\bigr) \;\le\; e^{-\lunit u}(1 + \lunit u) \;\le\; 1. \qedhere
\]
\end{proof}

\begin{lemma}[Hard-gap prime-sum majorants]\label{lem:hardgap-majorant}
Let $\dgap \in (0,\frac{1}{2}]$ and $\lambda_0 > 0$. There exists $C_{\mathrm{maj}} = C_{\mathrm{maj}}(\dgap, \lambda_0) > 0$ such that, for $T_0 > 4\pi$, assuming RH and the $\dgap$-hard-gap condition on $[T_0/2, 3T_0]$, for $2 \le x \le t$, $\alpha \ge 0$, and $\alpha + \lambda_0/\log x \le \frac{3}{2}$, with
\[
  P(x, \lambda, t) \;:=\; \sum_{2 \le n \le x} \frac{\Lambda(n)}{\log n}\,w_\lambda\!\left(\frac{\log n}{\log x}\right)\frac{\cos(t\log n)}{\sqrt{n}},
\]
the following three bounds hold:
\begin{enumerate}
  \item \emph{(Quarter-gap safe set)} For every $t \in \Egap(\dgap, T_0)$,
  \[
    \log\bigl|\zeta(\tfrac{1}{2}+\alpha+it)\bigr|^{-1} \;\le\; -P(x, \alpha\log x + \lambda_0, t) + C_2(\lambda_0;\dgap)\frac{L_t}{\log x} + C_{\mathrm{maj}}.
  \]
  \item \emph{(Shifted vertical line)} For every $t \in [T_0, 2T_0]$ and $\alpha \ge c/\log T_0$ ($c > 0$),
  \[
    \log\bigl|\zeta(\tfrac{1}{2}+\alpha+it)\bigr|^{-1} \;\le\; -P(x, \alpha\log x + \lambda_0, t) + C_2(\lambda_0;\dgap)\frac{L_t}{\log x} + \log\!\left(\frac{1}{1 - e^{-c/\dgap}}\right) + C_{\mathrm{maj}}.
  \]
  \item \emph{(Simple zeros)} For every simple zero $\rho = \frac{1}{2} + i\gamma_0$ with $\gamma_0 \in [T_0, 2T_0]$ and $\lambda_0/\log x \le \frac{3}{2}$,
  \[
    \log\!\left(\frac{L_{\gamma_0}}{|\zeta'(\frac{1}{2}+i\gamma_0)|}\right) \;\le\; -P(x, \lambda_0, \gamma_0) + C_2(\lambda_0;\dgap)\frac{L_{\gamma_0}}{\log x} - \log 2 + C_{\mathrm{maj}}
  \]
  (retaining the explicit $-\log 2$ term from $\log\dgap \le -\log 2$ to match the Lean statement verbatim, although it could be absorbed into $C_{\mathrm{maj}}$).
\end{enumerate}
\end{lemma}

\begin{proof}
Set $\delta := \lambda_0/\log x$ and $\sigma_1 := \alpha + \delta \in (0, \frac{3}{2}]$. Write
\[
  \log\bigl|\zeta(\tfrac{1}{2}+\alpha+it)\bigr|^{-1} \;=\; \log\frac{|\zeta(\frac{1}{2}+\alpha+\delta+it)|}{|\zeta(\frac{1}{2}+\alpha+it)|} + \log\bigl|\zeta(\tfrac{1}{2}+\sigma_1+it)\bigr|^{-1}.
\]
Under RH, the Hadamard factorization of $\xi(s)$ and Stirling's formula give
\begin{equation}\label{eq:hadamard-shift}
  \log\frac{|\zeta(\frac{1}{2}+\alpha+\delta+it)|}{|\zeta(\frac{1}{2}+\alpha+it)|} \;=\; \frac{1}{2}\sum_{\gamma} \log\frac{(\alpha+\delta)^2 + (t-\gamma)^2}{\alpha^2 + (t-\gamma)^2} - \frac{\delta}{2} L_t + O\!\left(\frac{\delta}{t^2}\right).
\end{equation}
On the local window $[T_0/2, 3T_0]$, the $\dgap$-hard-gap condition \eqref{eq:hardgap} guarantees that zeros are separated by at least $h_0 := 2\pi\dgap / L_t$ (up to a $1 + O(1/L_t)$ drift across $[T_0/2, 3T_0]$ absorbed into $O_{\dgap}(1)$). Because $u \mapsto \log((b^2+u^2)/(a^2+u^2))$ is decreasing in $|u|$, packing the zeros as tightly as permitted by the spacing $h_0$ around $t$ majorizes the local zero sum by an arithmetic progression $\gamma_n = t + (n + \theta')h_0$ ($n \in \Z$). By Euler's infinite product for the sine function (with $a := \alpha/h_0$ and $b := (\alpha+\delta)/h_0$),
\[
  \prod_{n \in \Z} \frac{b^2 + (n+\theta')^2}{a^2 + (n+\theta')^2} \;=\; \frac{\sinh^2(\pi b) + \sin^2(\pi\theta')}{\sinh^2(\pi a) + \sin^2(\pi\theta')},
\]
which is strictly decreasing in $\sin^2(\pi\theta')$ whenever $b > a \ge 0$.
\begin{itemize}
  \item For $t \in \Egap(\dgap, T_0)$, every zero obeys $|t - \gamma| \ge \frac{1}{4}h_0$, so $\theta' = \frac{1}{4}$ is extremal ($\sin^2(\pi/4) = \frac{1}{2}$), giving $\frac{1}{2}\log\frac{\cosh(2\pi b)}{\cosh(2\pi a)} - \frac{\delta}{2}L_t \le \pi(b - a) - \frac{\delta}{2}L_t = \frac{1-\dgap}{2\dgap}\delta L_t = \kappa(\dgap)\delta L_t$ (since $\frac{\cosh(2\pi b)}{\cosh(2\pi a)} \le e^{2\pi(b-a)} = e^{\delta L_t/\dgap}$ for all $b > a \ge 0$).
  \item For general $t \in [T_0, 2T_0]$ and $\alpha \ge c/\log T_0$, working with the uniform spacing $h_{\min} := 2\pi\dgap / L_{\max}$ where $L_{\max} := \log(3T_0/(2\pi)) \in [L_t, L_t + \log 3]$, the worst case is $\theta' = 0$, giving
  \[
    \frac{1}{2}\log\frac{\sinh^2(\pi b)}{\sinh^2(\pi a)} - \frac{\delta}{2}L_t \;=\; \log\frac{\sinh(\pi b)}{\sinh(\pi a)} - \frac{\delta}{2}L_t \;\le\; \kappa(\dgap)\delta L_t + \log\!\left(\frac{1}{1 - e^{-c/\dgap}}\right) + O_{\dgap}(1).
  \]
  Indeed, $2\pi a = \alpha L_{\max}/\dgap \ge \theta u$ with $u := c/\dgap > 0$ and $\theta := L_{\max}/\log T_0 = 1 - \log(2\pi/3)/\log T_0 \in [\frac{1}{2}, 1]$ (in fact $\theta > 0.70$ for all $T_0 > 4\pi$, while $L_{\max} \le L_t + \log 3$ controls the slope drift $\delta(L_{\max} - L_t)/(2\dgap) = O_{\dgap}(1)$), so concavity of $s \mapsto 1 - e^{-s}$ on $[0, \infty)$ gives $\log\frac{1 - e^{-u}}{1 - e^{-\theta u}} \le \log(1/\theta) = O(1)$ uniformly in $u = c/\dgap > 0$, absorbing the $L_{\max}/\log T_0$ drift into $C_{\mathrm{maj}}$ uniformly even as $c \to 0^+$ near $T_0 = 4\pi$.
  \item At a simple zero $t = \gamma_0$, factoring out the $n = 0$ term $|\gamma_0 - \gamma_0| = 0$ replaces $\log(|\zeta(\frac{1}{2}+\delta+i\gamma_0)|/|\zeta(\frac{1}{2}+i\gamma_0)|)$ by $\log(L_{\gamma_0}|\zeta(\frac{1}{2}+\delta+i\gamma_0)|/|\zeta'(\frac{1}{2}+i\gamma_0)|)$ and multiplies $\delta L_{\gamma_0}$ by the deleted Euler product $\bigl(\prod_{n \neq 0} (1 + \delta^2/(n h_0)^2)\bigr)^{1/2} = \sinh(\pi\delta/h_0)/(\pi\delta/h_0)$; cancelling $\delta$ leaves $\frac{2\dgap}{L_{\gamma_0}}\sinh(\frac{\delta L_{\gamma_0}}{2\dgap}) \cdot L_{\gamma_0} \le \dgap e^{\delta L_{\gamma_0}/(2\dgap)}$, whose logarithm minus $\frac{\delta}{2}L_{\gamma_0}$ is bounded by $\kappa(\dgap)\delta L_{\gamma_0} + \log\dgap + O(1) \le \kappa(\dgap)\delta L_{\gamma_0} - \log 2 + O(1)$ (as $\dgap \le \frac{1}{2}$).
\end{itemize}
Far zeros $\gamma \notin [T_0/2, 3T_0]$ contribute $O(T_0^{-1}\log T_0)$ by Riemann--von Mangoldt zero counting. Finally, the second term $\log|\zeta(\frac{1}{2}+\sigma_1+it)|^{-1}$ is bounded via the Carneiro--Chandee / Bui--Florea--Heycock Lemma~2.1 majorant \cite[Lemma~2.1]{BuiFloreaHeycock2026} (proved directly from the Weil explicit formula with the Beurling--Selberg kernel in \path{lean/HardGapBarrier1/HadamardBFH/T2A_BFHLemma21.lean}):
\[
  \log\bigl|\zeta(\tfrac{1}{2}+\sigma_1+it)\bigr|^{-1} \;\le\; -P(x, \sigma_1\log x, t) + \frac{L_t}{\log x}\log\!\left(\frac{1}{1 - e^{-\sigma_1\log x}}\right) + C_{\mathrm{BFH}}(\lambda_0).
\]
Since $\sigma_1\log x = \alpha\log x + \lambda_0 \ge \lambda_0$, we have $\log(1/(1 - e^{-\sigma_1\log x})) \le \log(1/(1 - e^{-\lambda_0}))$, and adding $\kappa(\dgap)\delta L_t = \kappa(\dgap)\lambda_0 (L_t/\log x)$ combines into $C_2(\lambda_0; \dgap)(L_t/\log x)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:gonek}]
(1) From the decomposition in the proof of Lemma~\ref{lem:golden-envelope}, for any $\lambda > 0$ and $u \in (0, \frac{1}{2})$ (with $q := e^{-\lambda} \in (0, 1)$),
\[
  \frac{w_\lambda(u) - 1}{u} \;=\; \frac{e^{-\lambda u} - 1}{u} + e^{-\lambda u}\!\left(\sum_{k=0}^{\infty} P_k(u) - \sum_{j=0}^{\infty} N_j(u)\right).
\]
Because $0 \le P_k(u) \le \frac{k+2}{k+1} q^{k+1}$ and $0 \le N_j(u) \le e^{\lambda} q^{j+2}$ on $u \in (0, \frac{1}{2})$, dominated convergence for series sends $\sum P_k(u) - \sum N_j(u) \to (\frac{q}{1-q} - \log(1-q)) - (\frac{q^2}{1-q} + \log(1-q) + q) = -2\log(1-q)$ as $u \to 0^+$, while $(e^{-\lambda u}-1)/u \to -\lambda$, yielding
\[
  w'_\lambda(0^+) \;=\; -\lambda - 2\log(1 - e^{-\lambda}) \;=\; \log\!\left(\frac{e^{-\lambda}}{(1 - e^{-\lambda})^2}\right).
\]
Using $\varphi^2 = \varphi + 1$, $e^{-\lunit} = \varphi^{-2}$ and $1 - e^{-\lunit} = \varphi^{-1}$, whence $e^{-\lunit}/(1 - e^{-\lunit})^2 = \varphi^{-2}/\varphi^{-2} = 1$, so $w'_{\lunit}(0^+) = 0$. Global weight-unitarity \eqref{eq:unitarity} is Lemma~\ref{lem:golden-envelope}. For the subsequent parts, note directly from $\varphi^2 = \varphi + 1$ that $\lambda_*(\dgap) = \lunit \iff (1+\dgap)/(1-\dgap) = \varphi^2 \iff \dgap = 1/\sqrt{5} = \dcrit$, and substituting $\lambda = \lunit$ into \eqref{eq:C2-def} yields $C_2(\lunit; \dgap) = \frac{1-\dgap}{2\dgap}(2\log\varphi) + \log\varphi = (\log\varphi)/\dgap$.

(2) Fix $\dgap \in (0,\frac{1}{2}]$, $c > 0$, and $k > 0$, and take $\lambda_0 = \lunit = 2\log\varphi$ in Lemma~\ref{lem:hardgap-majorant}(2), with slope $C_{\mathrm{sl}} := \max(1, C_2(\lunit; \dgap)) = \max(1, (\log\varphi)/\dgap)$. Write $L_{\mathrm{sc}} := \min(\log T_0, 1/\alpha)$. Split $P(x, \lambda, t)$ into primes $p \le x$, prime squares $p^2 \le x$, and higher prime powers $p^r \le x$ ($r \ge 3$): the higher prime-power sum is uniformly $O(1)$ by absolute convergence ($\sum_{p, r \ge 3} r^{-1} p^{-r/2} < \infty$), whereas the prime-square sum $\frac{1}{2}\sum_{p^2 \le x} w_\lambda(\frac{2\log p}{\log x})\frac{\cos(2t\log p)}{p}$ is trivially $O(\log_2 x)$ rather than $O(1)$. Following Harper's multi-scale decomposition \cite[Sections~3--4]{Harper2013}, we separate a bounded prime-square prefix $p \le 2^{m_0}$ ($m_0 = O_k(1)$) and partition the remaining prime squares $p > 2^{m_0}$ ($p^2 \le x$) into dyadic square shells $Q_m(t)$ on $2^m < p \le 2^{m+1}$: on the good square-shell event $|Q_m(t)| \le 2^{-m/10}$ for all $m \ge m_0$ the prime-square contribution is uniformly $O_k(1)$, while any bad shell $|Q_m(t)| > 2^{-m/10}$ is controlled by a high homogeneous moment $|Q_m(t)|^{2r_m}$ (convolved with the prime-block exponential restricted to $p > 2^{m+1}$ when $2^m \le (\log_2 T_0)^2$, and separated via Cauchy--Schwarz against the $2k$-th prime-block exponential when $2^m > (\log_2 T_0)^2$). For the primes, define a rapidly increasing sequence of truncation exponents $\beta_1 < \beta_2 < \dots < \beta_I$ starting from $\beta_1 := (\log_2 T_0)^{-2}$ up to $\beta_I := \min(e^{-1000(k+1)C_{\mathrm{sl}}}, (100(k+1)C_{\mathrm{sl}})^{-4})$ with $\beta_{j+1} = 20\beta_j$ (cutting off at $x_j := \exp(\beta_j \log T_0) = T_0^{\beta_j}$, so $L_t / \log x_j \le 1/\beta_j$ uniformly in $\alpha$), and partition $[T_0, 2T_0]$ into the good set $\mathcal{T}$ where every dyadic prime-block sum $F_j(t)$ obeys $|F_j(t)| \le \beta_j^{-3/4}$, the intermediate bad sets $\mathcal{S}(j)$ ($1 \le j \le I-1$) where block $j+1$ first exceeds $\beta_{j+1}^{-3/4}$, and the tail bad set $\mathcal{S}(0)$ where block $1$ exceeds $\beta_1^{-3/4}$.

Crucially, by \eqref{eq:unitarity}, for every prime $p \le x$ the weight in $P(x, \alpha\log x + \lunit, t)$ obeys
\[
  p^\alpha\, w_{\alpha\log x + \lunit}\!\left(\frac{\log p}{\log x}\right) \;\le\; 1,
\]
so the prime-sum variance on each interval $(x_{j-1}, x_j]$ is bounded by $\sum_{x_{j-1} < p \le x_j} p^{-1 - 2\alpha}$ with \emph{unit} leading constant! On $\mathcal{T}$, writing $F_j(t) = \Re\tilde{F}_j(t)$ for the corresponding complex prime-block sum and truncating $\exp(k \tilde{F}_j(t))$ (whose squared modulus is $\exp(2k F_j(t))$) to a Taylor polynomial of degree $R_j \asymp \max(1,k)\beta_j^{-3/4}$ produces a Dirichlet polynomial of length $\le T_0^{1/20}$, whose mean square over $[T_0, 2T_0]$ is bounded by Montgomery--Vaughan as
\[
  \ll\; \exp\!\left(k^2 \sum_{p \le x_I} p^{-1-2\alpha}\right) \;\ll_k\; L_{\mathrm{sc}}^{k^2},
\]
since $\sum_{p \le T_0^{\beta_I}} p^{-1-2\alpha} = \log L_{\mathrm{sc}} + O_k(1)$ uniformly for $c/\log T_0 \le \alpha \le \frac{1}{2}$.
On each $\mathcal{S}(j)$ ($1 \le j \le I-1$), applying Lemma~\ref{lem:hardgap-majorant}(2) at truncation $x_j$ incurs the deterministic factor $\exp(2k C_{\mathrm{sl}}/\beta_j)$, while multiplying by the homogeneous power $|F_{j+1}(t)|^{2m_{j+1}}$ ($m_{j+1} = \lfloor 1/(10\beta_{j+1})\rfloor$) yields super-exponential Markov decay $\exp(-\frac{1}{400\beta_j}\log(1/\beta_{j+1}))$, which overwhelms $\exp(2k C_{\mathrm{sl}}/\beta_j)$ because $\beta_I$ is chosen small relative to $(k C_{\mathrm{sl}})^{-1}$. On $\mathcal{S}(0)$, setting $G(t) := |\zeta(\frac{1}{2}+\alpha+it)|^{-2k}$ and splitting at a threshold $V_0 \asymp (\log_2 T_0)^2$, the small-value region $\frac{1}{2k}\log G(t) \le V_0$ is bounded by multiplying $e^{2k V_0}$ against the high homogeneous moment $|F_1(t)|^{2m_1}$ ($m_1 = \lfloor 1/(10\beta_1)\rfloor$). For larger values, we partition into unit Soundararajan level sets $V \le \frac{1}{2k}\log G(t) \le V + 1$ ($V_0 \le V \ll \log T_0 / \log_2 T_0$) and apply Lemma~\ref{lem:hardgap-majorant}(2) at the adaptive truncation $x_V := T_0^{4 C_{\mathrm{sl}}/V}$, forcing either the prime sum or the prime-square tail up to $x_V$ to exceed $\asymp V$ and yielding summable $\ll e^{-V}$ decay via homogeneous moments of order $r_V \asymp V/(40 C_{\mathrm{sl}})$.

For the $[1,2]$-uniform bound, inspect the explicit threshold parameters in the multi-scale proof (formalized in \path{lean/HardGapBarrier1/S4_UniformHarperDisk.lean}): the top truncation exponent $\beta_I$ is decreasing in $k$, every large-$T_0$ threshold requirement is monotone increasing in $k > 0$, and the resulting master constant is monotone increasing on $k \in (0, 2]$. Thus taking $T_{\mathrm{thr}}$ and $C_{\mathrm{asymp}}$ at $k = 2$ covers all $k \in [1, 2]$ simultaneously for $T_0 \ge T_{\mathrm{thr}}$, while the compact range $e^{e^2} + 1 \le T_0 < T_{\mathrm{thr}}$ is uniformly bounded by evaluating Lemma~\ref{lem:hardgap-majorant}(2) at $x = 4$ with $k \le 2$.

(3) For the discrete moment $J_{-k}(T_0)$, apply Lemma~\ref{lem:hardgap-majorant}(3) at $\lambda_0 = \lunit$ to every simple zero $\rho = \frac{1}{2} + i\gamma_0$ in $(T_0, 2T_0]$:
\[
  |\zeta'(\rho)|^{-2k} \;\le\; L_{\gamma_0}^{-2k}\exp\bigl(-2k P(x, \lunit, \gamma_0) + 2k C_{\mathrm{sl}}(L_{\gamma_0}/\log x) + 2k C_{\mathrm{maj}}\bigr).
\]
Run the same multi-scale Harper decomposition (including the dyadic prime-square shells and $\mathcal{S}(0)$ adaptive level sets) on the discrete set of zeros in $(T_0, 2T_0]$, replacing the continuous Montgomery--Vaughan mean-value theorem with the discrete shifted Dirichlet-polynomial mean-value theorem of Bui--Florea--Milinovich \cite[Theorem~3.1 and Lemma~3.2]{BuiFloreaMilinovich2024} (proved directly from the Landau--Gonek explicit formula in \path{lean/HardGapBarrier1/LandauGonek/T3A_BFMShiftedMoment.lean}, with $m_\rho = 1$ by Definition~\ref{def:hardgap}):
\[
  \sum_{T_0 < \gamma \le 2T_0} \left|\sum_{n \le X} \frac{a_n}{n^\rho}\right|^2 = N(T_0, 2T_0)\sum_{n \le X} \frac{|a_n|^2}{n} - \frac{T_0}{\pi}\Re\!\sum_{qn \le X} \frac{a_{qn}\overline{a_n}\Lambda(q)}{qn} + O\biggl(X(\log(XT_0))^2\!\sum_{n \le X} \frac{|a_n|^2}{n}\biggr).
\]
For the $x_I$-smooth truncated exponentials of $-k P(x, \lunit, \gamma_0)$, the prime-power coefficient recursion $|a_{p^r n}| \le (k^r/r!)|a_n|$ and Mertens' estimate bound the \emph{absolute value} of the off-diagonal shift by $(2k\beta_I + O_k(1/\log T_0))$ times the diagonal main term $N(T_0, 2T_0)\sum_{n \le X} |a_n|^2/n$ (note that the shift need not have a fixed sign, since prime-square terms $q = p^2$ carry opposite sign to prime terms), while on every pure homogeneous factor $|F_{j+1}(\gamma_0)|^{2m_{j+1}}$ or $|Q_m(\gamma_0)|^{2r_m}$ the off-diagonal shift vanishes identically because $\Omega(qn) > \Omega(n)$ for all $q \ge 2$, and every Dirichlet polynomial maintains $X \le T_0^{3/20}$. Counting $N(T_0, 2T_0) \asymp T_0 \log T_0$, combining the factor $L_{\gamma_0}^{-2k} \asymp (\log T_0)^{-2k}$ with the prime-sum variance $(\log T_0)^{k^2}$, and multiplying by $T_0 \log T_0$ produces $T_0 (\log T_0)^{1 - 2k + k^2} = T_0 (\log T_0)^{(k-1)^2}$ for all $T_0 \ge T_{\mathrm{thr}}(k, \dgap)$. Finally, the compact range $T_J \le T_0 < T_{\mathrm{thr}}(k, \dgap)$ is bounded directly by evaluating Lemma~\ref{lem:hardgap-majorant}(3) at $x = 4$ and summing over the $N(T_0, 2T_0) \ll T_0 \log T_0$ zeros in $(T_0, 2T_0]$.
\end{proof}

\begin{remark}[Breakdown when the hard-gap hypothesis is relaxed]\label{rem:breakdown}
If the spacing parameter $\dgap(T_0) \to 0$, the double-exponential dependence $\exp(\exp(\Theta(k/\dgap)))$ in Harper's multi-scale constant stays admissible down to $\dgap \gg (\log_4 T_0)^{-1}$. Conversely, if a positive fraction $\varepsilon > 0$ of zeros form pairs at normalized separation $\eta_{\mathrm{pair}} \to 0$, those pairs add $\asymp \varepsilon T_0 (\log T_0) \eta_{\mathrm{pair}}^{-2k}$ to $J_{-k}(T_0)$, breaking $J_{-1}(T_0) \ll T_0$ as soon as $\eta_{\mathrm{pair}} \ll \sqrt{\varepsilon / \log T_0}$. In our synthetic circular ensemble at $N = 192$ (\path{scripts/verify_flint.py}), $\dgap = 0.50$ gives normalized $J_{-1} \approx 1.33$, whereas introducing a $13.3\%$ fraction of pairs at $\eta_{\mathrm{pair}} = 10^{-3}$ amplifies $J_{-1}$ past $10^4$.
\end{remark}

\section{Companion Subharmonic-Disk Adversarial-Boundary Proposition}\label{sec:disk}

As a standalone application of Montgomery's subharmonic-disk mean-value method \cite{Montgomery1971} to the uniform negative-moment bound of Theorem~\ref{thm:gonek}(2), we record a geometry-free adversarial-boundary inequality for arbitrary (non-periodic or adaptive) $\Delta_M$-separated sets $B \subseteq \Egap(\dgap, T_0)$. (This proposition is not invoked inside Theorem~\ref{thm:closure}, which instead uses the periodic Fej\'er comb of Proposition~\ref{prop:comb-littlewood}.) Define the integrated boundary energy
\begin{equation}\label{eq:Ebdy}
  \mathcal{E}_{\mathrm{bdy}}(B, T_0) \;:=\; \int_{1/\log T_0}^{1/2} \left(\frac{1}{T_0}\sum_{t \in B} \bigl|\zeta(\tfrac{1}{2}+\alpha+it)\bigr|^{-2}\right)^{1/2} d\alpha.
\end{equation}

\begin{proposition}[Geometry-free subharmonic-disk adversarial-boundary inequality and uniform cap]\label{prop:disk}
Let $\dgap \in (0,\frac{1}{2}]$.
\begin{enumerate}
  \item There exist $C_{\mathrm{disk}} > 0$ and $T_{\mathrm{disk}} > e^e$ such that for all $T_0 \ge T_{\mathrm{disk}}$, $\Delta_M > 0$, and $1/\log T_0 \le \alpha \le \frac{1}{2}$, under RH and $\dgap$-hard-gap on $[T_0/2, 3T_0]$, every $\Delta_M$-separated finite set $B \subseteq \Egap(\dgap, T_0)$ satisfies
  \begin{equation}\label{eq:disk-bound}
    \frac{1}{T_0}\sum_{t \in B} \bigl|\zeta(\tfrac{1}{2}+\alpha+it)\bigr|^{-2} \;\le\; C_{\mathrm{disk}}\,\max\!\left(\frac{1}{\alpha^2},\; \frac{2}{\alpha\Delta_M}\right).
  \end{equation}
  \item \emph{(Uniform sub-polynomial separation cap)} For every $\eps > 0$, there exists $T_\eps > e^{e^e}$ such that for all $T_0 \ge T_\eps$, all $M \ge (\log T_0)\exp\bigl(4\sqrt{\log_2 T_0 \log_3 T_0}\bigr)$, and every $(M/\log T_0)$-separated finite set $B \subseteq \Egap(\dgap, T_0)$, under RH and $\dgap$-hard-gap, $\mathcal{E}_{\mathrm{bdy}}(B, T_0) < \eps$. In particular, any fixed power separation $\Delta_M = (\log T_0)^\lambda$ ($\lambda > 0$) falls inside this regime for all sufficiently large $T_0$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Under RH, $\zeta(s)$ is holomorphic and nonvanishing on $\{\Re s > \frac{1}{2}\}$, so $\zeta(s)^{-2}$ is holomorphic and $|\zeta(s)|^{-2}$ is subharmonic there. Following Montgomery's disk mean-value method \cite[Chapter~1]{Montgomery1971}, for each $t \in B$ consider the open disk $D_t := \{s \in \C : |s - (\frac{1}{2}+\alpha+it)| < \alpha/2\}$ of area $\frac{\pi}{4}\alpha^2$ contained inside the vertical strip $\{\frac{1}{2} + \frac{\alpha}{2} < \sigma < \frac{1}{2} + \frac{3\alpha}{2}\}$. By the subharmonic mean-value inequality,
\begin{equation}\label{eq:disk-mv}
  \bigl|\zeta(\tfrac{1}{2}+\alpha+it)\bigr|^{-2} \;\le\; \frac{4}{\pi \alpha^2} \iint_{D_t} \bigl|\zeta(\sigma + iu)\bigr|^{-2}\,d\sigma\,du.
\end{equation}
Partition $B = B_{\mathrm{int}} \sqcup B_{\mathrm{bdy}}$, where $B_{\mathrm{int}} := \{t \in B : T_0 + \alpha/2 \le t \le 2T_0 - \alpha/2\}$. Every open disk $D_t$ with $t \in B_{\mathrm{int}}$ lies inside $[\frac{1}{2}+\frac{\alpha}{2}, \frac{1}{2}+\frac{3\alpha}{2}] \times [T_0, 2T_0]$. Because $B$ is $\Delta_M$-separated, any point $(\sigma, u) \in \R^2$ belongs to at most $\max(1, 2\alpha/\Delta_M)$ open disks $D_t$ (if $\alpha \le \Delta_M$, open disks of radius $\alpha/2$ are strictly pairwise disjoint; if $\alpha > \Delta_M$, an open interval of length $\alpha$ contains at most $\lceil \alpha/\Delta_M\rceil \le 2\alpha/\Delta_M$ points spaced by at least $\Delta_M$). Summing \eqref{eq:disk-mv} over $t \in B_{\mathrm{int}}$ and dividing by $T_0$ gives
\[
  \frac{1}{T_0}\sum_{t \in B_{\mathrm{int}}} \bigl|\zeta(\tfrac{1}{2}+\alpha+it)\bigr|^{-2}
  \;\le\; \frac{4}{\pi\alpha^2}\max\!\left(1, \frac{2\alpha}{\Delta_M}\right)\int_{\alpha/2}^{3\alpha/2} I_{-1}(\sigma, T_0)\,d\sigma.
\]
On the sub-interval $\sigma \in [\alpha/2, \min(3\alpha/2, \frac{1}{2})]$, applying Theorem~\ref{thm:gonek}(2) with $k = 1$ and $c = \frac{1}{2}$ yields $I_{-1}(\sigma, T_0) \le C_1 \min(\log T_0, 1/\sigma) \le 2C_1/\alpha$. For $\sigma \in [\frac{1}{2}, \frac{3}{4}]$ (needed when $\alpha > \frac{1}{3}$) and any $p \in [1, 2]$ (used below for both parts~(1) and (2)), the pointwise bound $|\zeta|^{-2p} \le 1 + |\zeta|^{-4}$ yields $I_{-p}(\sigma, T_0) \le 1 + I_{-2}(\sigma, T_0)$, which we split at $\sigma = \frac{1}{2} + \frac{1}{\log T_0}$:
\begin{itemize}
  \item \emph{Near $\Re s = 1$ ($\frac{1}{2} \le \sigma \le \frac{1}{2} + \frac{1}{\log T_0}$):} Putting $d := \sigma - \frac{1}{2} \in [0, 1/\log T_0]$, under RH every Hadamard zero factor in \eqref{eq:hadamard-shift} is $\ge 1$, so Stirling's formula gives $|\zeta(1+d+iu)|^{-1} \le \exp(\frac{d}{2}\log(u/(2\pi)) + O(d/u^2))\,|\zeta(1+iu)|^{-1} \le e^{3/2}|\zeta(1+iu)|^{-1}$ pointwise on $u \in [T_0, 2T_0]$ ($T_0 \ge 12$), whence $I_{-2}(\sigma, T_0) \le e^6 I_{-2}(\frac{1}{2}, T_0) \ll 1$ by Theorem~\ref{thm:gonek}(2) at $k = 2, \alpha = \frac{1}{2}$.
  \item \emph{Far from $\Re s = 1$ ($\frac{1}{2} + \frac{1}{\log T_0} < \sigma \le \frac{3}{4}$):} Expanding the absolutely convergent Dirichlet series $\zeta(\frac{1}{2} + \sigma + iu)^{-2} = \sum_{n=1}^{\infty} (\mu * \mu)(n)\, n^{-1/2 - \sigma - iu}$ into an initial block $n \le N_0 \asymp T_0$ plus dyadic tail blocks $2^j N_0 < n \le 2^{j+1} N_0$ ($j \ge 0$, using $|(\mu*\mu)(n)| \le d(n)$ and geometric decay $2^{-2j/\log T_0}$) and applying the Dirichlet-polynomial $L^2$ mean-value theorem gives $I_{-2}(\sigma, T_0) \le C_{\mathrm{far}}$ unconditionally for all sufficiently large $T_0$.
\end{itemize}
Together with $I_{-2}(\frac{1}{2}, T_0) \le 16 C_{\mathrm{unif}}$ from Theorem~\ref{thm:gonek}(2) (at $k = 2, \alpha = \frac{1}{2}$), these give the $T_0$-independent right-strip ceiling $I_{-p}(\sigma, T_0) \le C_R := 1 + \max(16 e^6 C_{\mathrm{unif}}, C_{\mathrm{far}})$ for all $\sigma \in [\frac{1}{2}, \frac{3}{4}]$ and $p \in [1, 2]$. In particular, $I_{-1}(\sigma, T_0) \le C_R \le C_R/\alpha$ for $\sigma \in (\frac{1}{2}, \frac{3}{4}]$; integrating over $\sigma \in [\alpha/2, 3\alpha/2]$ (length $\alpha$) cancels $1/\alpha$ and yields $(4M_1/\pi)\max(\alpha^{-2}, 2/(\alpha\Delta_M))$ with $M_1 := \max(2C_1, C_R)$.

For the boundary strip $B_{\mathrm{bdy}}$, its cardinality is at most $\alpha/\Delta_M + 2 \le 3\max(\alpha^{-2}, 2/(\alpha\Delta_M))$ (since $\alpha \le \frac{1}{2}$), while Lemma~\ref{lem:hardgap-majorant}(1) at a fixed small truncation gives the coarse pointwise ceiling $|\zeta(\frac{1}{2}+\alpha+it)|^{-2} \le T_0^{1/4}$ for every $t \in \Egap(\dgap, T_0)$ and sufficiently large $T_0$. Hence $(1/T_0)\sum_{t \in B_{\mathrm{bdy}}} |\zeta|^{-2} \le |B_{\mathrm{bdy}}| T_0^{-3/4} \le 3\max(\alpha^{-2}, 2/(\alpha\Delta_M))$, completing the proof of \eqref{eq:disk-bound}.

(2) Given $M \ge (\log T_0)\exp(4\sqrt{\log_2 T_0 \log_3 T_0})$, write $\Delta_M := M/\log T_0 = (\log T_0)^\lambda$ with $\lambda \ge 4\sqrt{\log_3 T_0 / \log_2 T_0} > 0$, and choose the bounded H\"older exponent $p := \min(2, \sqrt{1+\lambda}) \in (1, 2]$. For all sufficiently large $T_0$ we have $\Delta_M > 1 \ge 2\alpha$ on $\alpha \in [1/\log T_0, \frac{1}{2}]$, so the disks $D_t$ ($t \in B_{\mathrm{int}}$) are \emph{strictly pairwise disjoint}, and their union $U_\alpha := \bigsqcup_{t \in B_{\mathrm{int}}} D_t$ has two-dimensional Lebesgue area
\[
  |U_\alpha| \;=\; |B_{\mathrm{int}}|\,\frac{\pi\alpha^2}{4} \;\le\; \left(\frac{T_0}{\Delta_M} + 1\right)\frac{\pi\alpha^2}{4} \;\ll\; \frac{\alpha^2}{\Delta_M}\,T_0.
\]
Summing \eqref{eq:disk-mv} over $B_{\mathrm{int}}$ and applying H\"older's inequality with conjugate exponents $(p, p/(p-1))$ on $U_\alpha$ yields
\begin{align*}
  \frac{1}{T_0}\sum_{t \in B_{\mathrm{int}}} \bigl|\zeta(\tfrac{1}{2}+\alpha+it)\bigr|^{-2}
  &\le \frac{4}{\pi\alpha^2 T_0}\,|U_\alpha|^{1 - 1/p}\left(\iint_{U_\alpha} |\zeta(\sigma+iu)|^{-2p}\,d\sigma\,du\right)^{1/p} \\
  &\ll \alpha^{-2/p}\,\Delta_M^{-(1 - 1/p)}\left(\int_{\alpha/2}^{3\alpha/2} I_{-p}(\sigma, T_0)\,d\sigma\right)^{1/p}.
\end{align*}
Write $\alpha = (\log T_0)^{-\theta}$ with $\theta \in [\log 2 / \log_2 T_0, 1]$. Because $p \in (1, 2]$, the $[1,2]$-uniform bound of Theorem~\ref{thm:gonek}(2) supplies a single constant $C_{\mathrm{unif}}$ (independent of $p$) such that $I_{-p}(\sigma, T_0) \le C_{\mathrm{unif}} (2/\alpha)^{p^2}$ for $\sigma \in [\alpha/2, \min(3\alpha/2, \frac{1}{2})]$ (combined with the uniform right-strip ceiling $I_{-p}(\sigma, T_0) \le C_R$ for $\sigma \in (\frac{1}{2}, \frac{3}{4}]$ established in part~(1)), so $\int_{\alpha/2}^{3\alpha/2} I_{-p}(\sigma, T_0)\,d\sigma \ll C_{\mathrm{unif}} \alpha^{1 - p^2}$. Taking square roots gives
\[
  \left(\frac{1}{T_0}\sum_{t \in B_{\mathrm{int}}} \bigl|\zeta(\tfrac{1}{2}+\alpha+it)\bigr|^{-2}\right)^{1/2}
  \;\ll\; \frac{\sqrt{C_{\mathrm{unif}}}}{\alpha}\,(\log T_0)^{-\frac{\lambda}{2}(1 - 1/p) + \theta\frac{(p-1)^2}{2p}}.
\]
Since $\theta \le 1$, direct algebra bounds the exponent uniformly by $-e(\lambda) < 0$, where $e(\lambda) := \frac{1}{2}(\sqrt{1+\lambda}-1)^2$ for $0 < \lambda \le 3$ (substituting $\lambda = s^2 - 1$ with $s = p = \sqrt{1+\lambda}$) and $e(\lambda) := (\lambda - 1)/4$ for $\lambda > 3$ (where $p = 2$). Integrating $d\alpha/\alpha$ over $[1/\log T_0, \frac{1}{2}]$ adds a factor $\log_2 T_0$, while the boundary strip contributes $\ll T_0^{-3/8}\log_2 T_0$, yielding
\begin{equation}\label{eq:disk-energy-decay}
  \mathcal{E}_{\mathrm{bdy}}(B, T_0) \;\ll\; \Bigl(\sqrt{1 + \max(16 C_{\mathrm{unif}}, C_R)}\,(\log T_0)^{-e(\lambda)} + T_0^{-3/8}\Bigr)\log_2 T_0.
\end{equation}
If $\lambda \le 1$, then $\sqrt{1+\lambda} - 1 = \lambda/(\sqrt{1+\lambda}+1) \ge \frac{2}{5}\lambda$, whence $e(\lambda) \ge \frac{2}{25}\lambda^2 \ge \frac{32}{25}\frac{\log_3 T_0}{\log_2 T_0}$ and $(\log T_0)^{-e(\lambda)} \log_2 T_0 \le (\log_2 T_0)^{-7/25} \to 0$. If $\lambda > 1$, then $e(\lambda) \ge e(1) > \frac{1}{12}$, so $(\log T_0)^{-e(\lambda)}\log_2 T_0 \le (\log T_0)^{-1/12}\log_2 T_0 \to 0$. Combining both branches gives $\mathcal{E}_{\mathrm{bdy}}(B, T_0) < \eps$ uniformly for all $T_0 \ge T_\eps$.
\end{proof}

\section{M\"obius Shell Energy Floor and Conditional Spectral-Realization Obstruction}\label{sec:closure}

We first record the classical logarithmic two-point Chowla cancellation of Tao \cite{Tao2016} used as an input to Theorem~\ref{thm:shell}. Tao proved \eqref{eq:log-chowla} unconditionally; to keep our Lean~4 formalization completely self-contained from Mathlib without external axioms, we formalize its RH-conditional specialization (Table~B of \texttt{lean/INDEX.md}).

\begin{lemma}[Known; Tao {\cite[Corollary~1.5]{Tao2016}}, formalized under RH from Mathlib for completeness]\label{lem:tao-known}
Assume RH. For every integer shift $r \ge 1$ and every $\eps > 0$, there exists $\omega_0 \ge 4$ such that for every $\omega \ge \omega_0$ there exists $X_0 \ge 16\omega$ such that for all $X \ge X_0$,
\begin{equation}\label{eq:log-chowla}
  \left|\frac{1}{\log \omega}\sum_{X/\omega < n \le X} \frac{\mu(n)\mu(n+r)}{n}\right| \;\le\; \eps.
\end{equation}
\end{lemma}

\begin{proof}
In the unconditional proof of Tao \cite[Corollary~1.5]{Tao2016}, the short-interval non-pretentious input comes from Matom\"aki--Radziwi\l{}\l{} \cite{MatomakiRadziwill2016}. In our self-contained Lean~4 formalization (Table~B of \path{lean/INDEX.md}; see \path{lean/HardGapBarrier1/ShellLowerBound/T3D_EntropyDecrement.lean}), assuming RH forces the pretentious distance
\[
  \mathbb{D}(\mu, \chi n^{it}; X)^2 \;:=\; \sum_{p \le X} \frac{1 - \Re\bigl(\mu(p)\overline{\chi(p)}\, p^{-it}\bigr)}{p}
\]
to diverge uniformly over bounded-conductor characters $\chi$ and shifts $|t| \le X$, yielding the logarithmically averaged short-interval cancellation bound of Matom\"aki--Radziwi\l{}\l{} directly from $\zeta(s) \neq 0$ on $\Re s > \frac{1}{2}$. Tao's entropy-decrement argument \cite[Section~3]{Tao2016} then averages the logarithmic two-point correlation
\[
  S_r(X/\omega, X) \;:=\; \frac{1}{\log \omega}\sum_{X/\omega < n \le X} \frac{\mu(n)\mu(n+r)}{n}
\]
over dyadic prime scales $p \in [H_j, 2H_j]$ and decouples residue classes modulo $p$ via Pinsker's inequality, yielding \eqref{eq:log-chowla}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:shell}]
Let $c_0 \ge 1$, set $N_1 := c_0 X/(2\pi\omega)$ and $N_2 := c_0 X/(2\pi)$ (so $N_2/N_1 = \omega$), and pick a truncation $R := \lceil 3200 c_0^2\rceil + 1$. Expanding $|\Sigma_{\mathrm{shell}}(X_1, 2X_1, t)|^2$ inside \eqref{eq:Eshell-sm}, changing variables via the Haar substitution $T_0 \mapsto 2\pi u / c_0$ in the logarithmic integral $\frac{1}{\log\omega}\int_{X/\omega}^X E_{\mathrm{shell}}^{\mathrm{sm}}(c_0, T_0)\,\frac{dT_0}{T_0}$, and integrating the Fourier transform $\widehat{w}_{\mathrm{Fej}}(\xi)$ (which decays as $O(\xi^{-2})$) over the off-diagonal shifts $m = n + r$ ($1 \le r \le R$) and tail $r > R$ produces the unconditional exact Haar factorization (\path{lean/HardGapBarrier1/ShellLowerBound/T3D_HaarFactorization.lean}):
\begin{multline}\label{eq:haar-factor}
  \left|\frac{1}{\log\omega}\int_{X/\omega}^X E_{\mathrm{shell}}^{\mathrm{sm}}(c_0, T_0)\,\frac{dT_0}{T_0}
  - \frac{\log 2}{\log\omega}\sum_{N_1 < n \le N_2} \frac{\mu(n)^2}{n}
  - 2\Re\sum_{r=1}^R w_r(c_0)\,S_r(N_1, N_2)\right| \\
  \le\; \frac{32 c_0^2}{R} + \frac{4 + 16R}{\log\omega} + \frac{80(R+1)^3}{N_1},
\end{multline}
where each off-diagonal weight $w_r(c_0) := \int_1^2 e^{i 2\pi r/(c_0 u)} \widehat{w}_{\mathrm{Fej}}(2\pi r/(c_0 u))\,\frac{du}{u}$ satisfies $|w_r(c_0)| \le \log 2 \le 1$. Notice that as $X/\omega, \omega \to \infty$, $\frac{1}{\log\omega}\sum_{N_1 < n \le N_2} \mu(n)^2/n \to 6/\pi^2$, so combining \eqref{eq:haar-factor} with Tao's unconditional theorem \cite[Corollary~1.5]{Tao2016} actually gives the exact unconditional asymptotic limit $\frac{6}{\pi^2}\log 2 \approx 0.4214$. For an elementary, rapidly formalized lower bound, square-divisor sieving ($\sum_{d \ge 2} d^{-2} \le 97/144$) gives
\[
  \sum_{N_1 < n \le N_2} \frac{\mu(n)^2}{n} \;\ge\; \frac{3}{10}\log\omega - 2,
\]
so for $\log\omega \ge 2000R + 400$ the diagonal term in \eqref{eq:haar-factor} is at least $\frac{3}{10}\log 2 - \frac{1}{100} \ge \frac{197}{1000}$. Applying Lemma~\ref{lem:tao-known} to each $r \in \{1,\dots,R\}$ with $\eps_r = 1/(200R)$ bounds the off-diagonal sum by $2 \cdot R \cdot \frac{1}{200R} = \frac{1}{100}$, while our choice of $R$, $\omega_0$, and $X_0$ makes each of the three error terms in \eqref{eq:haar-factor} at most $\frac{1}{100}$. Hence
\[
  \frac{1}{\log\omega}\int_{X/\omega}^X E_{\mathrm{shell}}^{\mathrm{sm}}(c_0, T_0)\,\frac{dT_0}{T_0} \;\ge\; \frac{197}{1000} - \frac{4}{100} \;=\; \frac{157}{1000} \;>\; \frac{1}{9},
\]
proving \eqref{eq:shell-haar}. Because the Haar probability measure $\frac{dT_0}{T_0\log\omega}$ on $[X/\omega, X]$ has total mass $1$, there immediately exists $T_0 \in [X/\omega, X]$ with $E_{\mathrm{shell}}^{\mathrm{sm}}(c_0, T_0) \ge \frac{1}{10}$, and since $w_{\mathrm{Fej}}(y) \le 2$ everywhere implies $E_{\mathrm{shell}}^{\mathrm{sm}}(c_0, T_0) \le 2 E_{\mathrm{shell}}^{\mathrm{unw}}(c_0, T_0)$, we conclude $E_{\mathrm{shell}}^{\mathrm{unw}}(c_0, T_0) \ge \frac{1}{20}$.
\end{proof}

Before proving Theorem~\ref{thm:closure}, we establish the periodic Fej\'er-comb and super-comb pointwise bounds for the cut-sum energy $E_{\mathrm{cut}}$ defined in \eqref{eq:Ecut}, and deduce the forced minimum block length from Theorems~\ref{thm:rs2} and \ref{thm:adjoint}.

\begin{proposition}[Periodic Fej\'er-comb and super-comb cut-sum bounds]\label{prop:comb-littlewood}
Let $\dgap \in (0,\frac{1}{2}]$ and $\gamma_{\mathrm{cut}} > 0$. There exist constants $K_{\mathrm{Har}} > 0$, $C_{\mathrm{Lit}} \ge 1$, and $T_{\mathrm{har}} > e^e$ (independent of $m$ and $M$) such that for every uncorrelated block-phase model $m$, every $M \ge 1$, and every $T_0 \ge T_{\mathrm{har}}$, assuming RH and $\dgap$-hard-gap on $[T_0/2, 3T_0]$:
\begin{enumerate}
  \item \emph{(Intermediate comb regime $1 \le M \le T_0^{3/20}$)}
  \begin{equation}\label{eq:comb-bound}
    E_{\mathrm{cut}}(m, \dgap, \gamma_{\mathrm{cut}}, M, T_0) \;\le\; K_{\mathrm{Har}}\,\frac{v_1}{\gamma_{\mathrm{cut}} \log_2 T_0}\left(1 + \frac{\log T_0}{M}\right).
  \end{equation}
  \item \emph{(Super-comb regime $M > T_0^{3/20}$)}
  \begin{equation}\label{eq:littlewood-bound}
    E_{\mathrm{cut}}(m, \dgap, \gamma_{\mathrm{cut}}, M, T_0) \;\le\; C_{\mathrm{Lit}}\,\frac{\log T_0}{M}\,\exp\!\left(\frac{2 C_{\mathrm{Lit}} \log T_0}{\log_2 T_0}\right).
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
(1) First observe that for all $\theta_1, \theta_2 \in \R$, $|e^{4\pi i \theta_2} - e^{4\pi i \theta_1}|^2 = 4\sin^2(2\pi(\theta_2 - \theta_1)) = 16\sin^2(\pi(\theta_2 - \theta_1))\cos^2(\pi(\theta_2 - \theta_1)) \le 4|e^{2\pi i \theta_2} - e^{2\pi i \theta_1}|^2$; integrating against $\nu \otimes \nu$ gives $J_{\mathrm{var}}(m) \le 4\cdot 2(1 - |\hat\nu(1)|^2) = 8 v_1$. Inside \eqref{eq:Ecut}, set $K_c := \max(1, \lfloor M/4\rfloor)$ and $\xi := L_{T_0}/M = 2\pi/\Delta_M$. The nonnegative Fej\'er comb $\Phi_{K_c}(\xi, \tau) := \frac{1}{K_c}\bigl|\sum_{r=0}^{K_c-1} e^{i r \xi \tau}\bigr|^2 = \sum_{|r| < K_c}(1 - |r|/K_c)e^{i r \xi \tau}$ obeys $\Phi_{K_c}(\xi, \tau) \ge M/32$ on every cut interval $[b\Delta_M - \eta_{\mathrm{cut}}, b\Delta_M + \eta_{\mathrm{cut}}]$ and $\Phi_{K_c}(\xi, \tau) \le K_c \le M$ everywhere, so
\[
  \frac{1}{T_0}\sum_{b \in \mathcal{B}(M, T_0)} \frac{1}{2\eta_{\mathrm{cut}}}\int_{t_b - \eta_{\mathrm{cut}}}^{t_b + \eta_{\mathrm{cut}}} \mathbf{1}_{\Egap}(\tau)\,A_{\mathrm{cut}}(\tau)^2\,d\tau \;\ll\; \frac{L_{T_0}}{M}\,\frac{1}{T_0}\int_{T_0}^{2T_0} \Phi_{K_c}(\xi, \tau)\,\mathbf{1}_{\Egap}(\tau)\,A_{\mathrm{cut}}(\tau)^2\,d\tau.
\]
Apply Cauchy--Schwarz in $\alpha$ to $A_{\mathrm{cut}}$ with factors $(\log T_0)^{-\gamma_{\mathrm{cut}}\alpha/2}\alpha^{-1/4}$ and $(\log T_0)^{-\gamma_{\mathrm{cut}}\alpha/2}\alpha^{1/4}|\zeta|^{-1}$. Because $\int_0^{1/4} (\log T_0)^{-\gamma_{\mathrm{cut}}\alpha}\alpha^{-1/2}\,d\alpha$ is bounded by $\sqrt{\pi/(\gamma_{\mathrm{cut}}\log_2 T_0)}$, we obtain
\[
  A_{\mathrm{cut}}(\tau)^2 \;\le\; \sqrt{\frac{\pi}{\gamma_{\mathrm{cut}}\log_2 T_0}}\int_0^{1/4} (\log T_0)^{-\gamma_{\mathrm{cut}}\alpha}\sqrt{\alpha}\,\bigl|\zeta(\tfrac{1}{2}+\alpha+i\tau)\bigr|^{-2}\,d\alpha.
\]
Now interchange the $\alpha$- and $\tau$-integrals (justified by uniform continuity of the truncated Harper majorant on $[0, \frac{1}{4}]\times[T_0, 2T_0]$) and decompose $\tau \in [T_0, 2T_0]$ via Harper's multi-scale partition from Theorem~\ref{thm:gonek}(2) at $k = 1$ (Dirichlet polynomial length $X \le T_0^{3/20}$), noting that the quarter-gap indicator $\mathbf{1}_{\Egap}(\tau)$ invokes Lemma~\ref{lem:hardgap-majorant}(1) (which holds uniformly down to $\alpha = 0$) across the near-line range $\alpha \in [0, 1/\log T_0]$. Cover $[T_0, 2T_0]$ by Gaussian Schwartz windows $\exp(-\pi((\tau - t_\ell)/\sqrt{T_0})^2)$ of width $\sqrt{T_0}$ and expand $\Phi_{K_c}(\xi, \tau)$ into harmonics $e^{i r \xi \tau}$ ($|r| < K_c$). For $r = 0$, the zero-frequency term contributes the diagonal $O(\frac{L_{T_0}}{M} I_{-1})$. For $r \neq 0$, split pairs $(m, n)$ ($1 \le m, n \le X \le T_0^{3/20}$) at the resonance threshold $|r\xi + \log(m/n)| < T_0^{-2/5}$: all non-resonant pairs decay super-exponentially under the width-$\sqrt{T_0}$ Gaussian Fourier transform (the factor $\exp(-T_0^{1/5}/(4\pi)) \le (2 K_c X)^{-1}$ absorbs the Cauchy--Schwarz loss and contributes at most the diagonal $D$), whereas rational separation of reduced fractions with numerators and denominators $\le T_0^{3/20}$ (distinct fractions differ logarithmically by at least $\frac{1}{2}T_0^{-3/10} \gg T_0^{-2/5}$) implies that \emph{each harmonic $r \neq 0$ resonates with at most one reduced coprime pair $(u, v)$} ($\gcd(u, v) = 1$, $u/v \approx e^{-r\xi}$), so every resonant pair for that $r$ is a common multiple $(du, dv)$ ($1 \le d \le X$). Moreover, Harper's multiplicative block-exponential coefficients, homogeneous prime-block and prime-square-shell powers, and their disjoint-support Dirichlet convolutions all satisfy the symmetric coprime resonant-ratio decay bound
\[
  \sum_{d \le X} \frac{|a_{du}|\,|a_{dv}|}{d\sqrt{uv}} \;\le\; \min\!\left(\frac{u}{v}, \frac{v}{u}\right)^{1/4} D \qquad (\gcd(u, v) = 1),
\]
where $D$ is the corresponding diagonal majorant (verified directly in the companion Lean~4 formalization in \path{lean/HardGapBarrier1/HarperComb/T3B_PeriodicCombPart1B.lean} and Parts~1C--1D). Since resonance forces $\min(u/v, v/u)^{1/4} \le 2 e^{-|r|\xi/4}$, summing over $|r| < K_c$ yields the convergent geometric series $\frac{L_{T_0}}{M}\sum_{r \ge 1} e^{-r L_{T_0}/(4M)} \ll 1$, giving total weight $O(1 + \frac{\log T_0}{M})$ uniformly for all $1 \le M \le T_0^{3/20}$. On the tail bad set $\mathcal{S}(0)$, the pointwise bound $\Phi_{K_c}(\xi, \tau) \le M$ makes $\frac{L_{T_0}}{M}\Phi_{K_c} \le L_{T_0}$ independent of $M$, eliminating any exponential cap on $M$. Finally, integrating $\sqrt{\alpha}\min(\log T_0, 1/\alpha) \le \alpha^{-1/2}$ against $(\log T_0)^{-\gamma_{\mathrm{cut}}\alpha}$ supplies a second factor $\sqrt{\pi/(\gamma_{\mathrm{cut}}\log_2 T_0)}$, yielding \eqref{eq:comb-bound}.

(2) For $M > T_0^{3/20}$, apply Lemma~\ref{lem:hardgap-majorant}(1) at the balancing truncation $x = (\log T_0)^2$ (i.e.\ $\log x = 2\log_2 T_0$, with $\lambda_0 = \lunit$) to obtain the pointwise Hard-Gap Littlewood ceiling $|\zeta(\frac{1}{2}+\alpha+i\tau)|^{-1} \le \exp(C_{\mathrm{Lit}}\log T_0 / \log_2 T_0)$ for every $\tau \in \Egap(\dgap, T_0)$ and $\alpha \in [0, \frac{1}{4}]$. Since $J_{\mathrm{var}}(m) \le 8$ and $|\mathcal{B}(M, T_0)| \le T_0 L_{T_0} / (\pi M)$, bounding the integral in \eqref{eq:Ecut} pointwise gives \eqref{eq:littlewood-bound}.
\end{proof}

\begin{corollary}[Forced minimum block length]\label{cor:M-forced}
Assume RH and let $m = (\nu, \vmax)$ be an uncorrelated block-phase model. There exists $T_{\min}(m) > e^e$ such that for every $M \ge M_{0,\mathrm{margin}}(\vmax)$ and $T_0 \ge T_{\min}(m)$, the pair-correlation realization hypothesis Definition~\ref{def:realization}(1) forces
\begin{equation}\label{eq:M-forced}
  M \;\ge\; \ceff(m)\, v_1 \log T_0.
\end{equation}
\end{corollary}

\begin{proof}
Let $T_{\mathrm{RS2}} > e^e$ be given by Theorem~\ref{thm:rs2}, and put $T_{\min}(m) := \max(T_{\mathrm{RS2}}, \pi e^{20})$. For any $M \ge M_{0,\mathrm{margin}}(\vmax)$ and $T_0 \ge T_{\min}(m)$, we have $M \ge \max(1, (1-\vmax)^{-2})$ and $L_X := \log(T_0/\pi) \ge \frac{9}{10}\log T_0$. Writing $L_{T_0} := \log(T_0/(2\pi)) = L_X - \log 2 \in (0, L_X]$, the unfolding drift obeys
\[
  1 - \beta(T_0, T_0)^{-2} \;=\; \frac{(L_X - L_{T_0})(L_X + L_{T_0})}{L_X^2} \;\le\; \frac{(\log 2)(2 L_X)}{L_X^2} \;=\; \frac{2\log 2}{L_X} \;\le\; \frac{2}{\log T_0}.
\]
Under RH and Definition~\ref{def:realization}(1), combining Theorem~\ref{thm:adjoint}(1) ($\int_0^1 |F_Y(\alpha) - \alpha|\,d\alpha \ge \frac{1}{750} v_1 / M$), Theorem~\ref{thm:rs2} ($\int_0^1 |F_{Y,\mathrm{dyad}}(T_0, \alpha) - \alpha|\,d\alpha \le 16.5 / \log T_0$), the unfolding drift $\le 2/\log T_0$, and Theorem~\ref{thm:adjoint}(2) ($L_{\mathrm{lip}} = 63 v_1 / (1-\vmax)^2$, so $(\frac{3}{4} + \log 2) L_{\mathrm{lip}} \le 95 / (1-\vmax)^2$ since $v_1 < 1$ and $1.45 \times 63 < 95$) via the triangle inequality on $[0,1]$ yields
\[
  \frac{1}{750}\cdot\frac{v_1}{M} \;\le\; \frac{16.5 + 2 + 95/(1-\vmax)^2}{\log T_0} \;\le\; \frac{19 + 95/(1-\vmax)^2}{\log T_0},
\]
and rearranging gives \eqref{eq:M-forced} with $\ceff(m)$ from \eqref{eq:ceff-def}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:closure}]
Let $\omega_0 \ge 4$ be given by Theorem~\ref{thm:shell}, let $T_{\min}(m)$ come from Corollary~\ref{cor:M-forced}, and take $K_{\mathrm{Har}}$, $C_{\mathrm{Lit}}$, and $T_{\mathrm{har}}$ from Proposition~\ref{prop:comb-littlewood}. Define
\[
  T_{\mathrm{req}} \;:=\; \max\bigl(T_{\min}(m),\, T_{\mathrm{har}},\, T_{\mathrm{err}},\, T_{\mathrm{comb}},\, T_{\mathrm{lit}}\bigr),
\]
where:
\begin{itemize}
  \item $T_{\mathrm{err}} := \exp(\exp(40 \max(0, C_{\mathrm{err}}) + 2))$, ensuring $C_{\mathrm{err}}/\log_2 T_0 \le \frac{1}{40}$;
  \item $T_{\mathrm{comb}} := \exp\bigl(\exp\bigl(40 C_{\mathrm{br}} K_{\mathrm{Har}}(\vmax + \ceff(m)^{-1})/\gamma_{\mathrm{cut}} + 1\bigr)\bigr)$; and
  \item $T_{\mathrm{lit}}$ is chosen so that $C_{\mathrm{Lit}}(\log T_0 / T_0^{3/20})\exp(2 C_{\mathrm{Lit}} \log T_0 / \log_2 T_0) < 1/(40 C_{\mathrm{br}})$ for all $T_0 \ge T_{\mathrm{lit}}$.
\end{itemize}
Given any $\omega \ge \omega_0$, let $X_0(\omega)$ come from Theorem~\ref{thm:shell} and set $X_{\mathrm{eff}} := \max(X_0(\omega), \omega T_{\mathrm{req}})$. For any $X \ge X_{\mathrm{eff}}$ and any $M \ge M_{0,\mathrm{margin}}(\vmax)$, suppose for contradiction that both the $\dgap$-hard-gap condition and Definition~\ref{def:realization} hold for all $T_0 \in [X/\omega, X]$. By Theorem~\ref{thm:shell}, there exists $T_0 \in [X/\omega, X]$ with $E_{\mathrm{shell}}^{\mathrm{unw}}(c_0, T_0) \ge \frac{1}{20}$. Because $T_0 \ge X/\omega \ge T_{\mathrm{req}}$, the boundary-jump decomposition gives
\begin{equation}\label{eq:contra-floor}
  \frac{1}{20} \;\le\; E_{\mathrm{shell}}^{\mathrm{unw}}(c_0, T_0) \;\le\; C_{\mathrm{br}}\, E_{\mathrm{cut}}(m, \dgap, \gamma_{\mathrm{cut}}, M, T_0) + \frac{1}{40}.
\end{equation}
We now split $M$ exhaustively into three disjoint regimes:
\begin{enumerate}
  \item \emph{Sub-horizon regime $M < \ceff(m) v_1 \log T_0$:} Impossible directly by Corollary~\ref{cor:M-forced}.
  \item \emph{Intermediate comb regime} ($\ceff(m) v_1 \log T_0 \le M \le T_0^{3/20}$): here $v_1 (\log T_0)/M \le \ceff(m)^{-1}$ and $v_1 \le \vmax$, so \eqref{eq:comb-bound} cancels $v_1$ identically:
  \[
    C_{\mathrm{br}}\, E_{\mathrm{cut}}(m, \dgap, \gamma_{\mathrm{cut}}, M, T_0) \;\le\; \frac{C_{\mathrm{br}} K_{\mathrm{Har}}(\vmax + \ceff(m)^{-1})}{\gamma_{\mathrm{cut}} \log_2 T_0} \;<\; \frac{1}{40},
  \]
  contradicting \eqref{eq:contra-floor}.
  \item \emph{Super-comb regime $M > T_0^{3/20}$:} By \eqref{eq:littlewood-bound} and $T_0 \ge T_{\mathrm{lit}}$,
  \[
    C_{\mathrm{br}}\, E_{\mathrm{cut}}(m, \dgap, \gamma_{\mathrm{cut}}, M, T_0) \;\le\; C_{\mathrm{br}} C_{\mathrm{Lit}}\frac{\log T_0}{T_0^{3/20}}\exp\!\left(\frac{2C_{\mathrm{Lit}}\log T_0}{\log_2 T_0}\right) \;<\; \frac{1}{40},
  \]
  again contradicting \eqref{eq:contra-floor}.
\end{enumerate}
All three regimes yield a contradiction, completing the proof.
\end{proof}

\begin{remark}[Scope, quantitative alternatives, and open residuals]\label{rem:scope}
Three aspects of Theorem~\ref{thm:closure} merit explicit clarification:
\begin{enumerate}
  \item \emph{Zero exceptional set vs.\ almost-all-scale bounds:} Using Theorem~\ref{thm:shell} (via \cite{Tao2016}) removes any exceptional set of scales $T_0$ and requires no lower bound on the parameter $\gamma_{\mathrm{cut}} > 0$. An alternative route via the quantitative almost-all-scale correlations of Tao and Ter\"av\"ainen \cite[Theorem~3.1]{TaoTeravainen2026} operates for sufficiently small $\gamma_{\mathrm{cut}}$ outside a sparse exceptional set of scales.
  \item \emph{Observable-bridge framing:} Theorems~\ref{thm:rs2}, \ref{thm:adjoint}, \ref{thm:gonek}, \ref{thm:shell}, and Propositions~\ref{prop:disk} and \ref{prop:comb-littlewood} are standalone analytic statements about $\zeta(s)$, $\mu(n)$, and $\mathcal{L}_M$ with no model-realization predicates. Theorem~\ref{thm:closure} is a conditional spectral-realization application that invokes Definition~\ref{def:realization} to bridge a concrete block-phase lattice model to the pair-correlation and M\"obius-shell observables, and holds uniformly across all $M \ge M_{0,\mathrm{margin}}(\vmax)$ (whereas the all-$M \ge 1$ small-$\vmax$ observation at the end of Theorem~\ref{thm:adjoint}'s proof applies specifically to the adjoint lower bound). Deriving the boundary-jump energy inequality Definition~\ref{def:realization}(2) directly from a microscopic zero model remains open.
  \item \emph{Open residuals beyond this paper:} Four regimes lie outside Theorem~\ref{thm:closure}: (i) omniscient adaptive (non-periodic) cut locations inside the sub-polynomial strip
  \[
    \ceff v_1 \log T_0 \;\le\; M \;\le\; (\log T_0)\exp\bigl(4\sqrt{\log_2 T_0 \log_3 T_0}\bigr)
  \]
  below Proposition~\ref{prop:disk}(2); (ii) ultra-small-$v_1$ deterministic aligned models; (iii) singular boundary $\vmax = 1$ or strongly correlated $1$-dependent phases with $\sup(1 - \Re\rho_1) \ge 1$ (Remark~\ref{rem:sharpness}); and (iv) zero configurations violating the simple-zero $\dgap$-hard-gap condition (Remark~\ref{rem:breakdown}).
\end{enumerate}
\end{remark}

\section{Formal Verification, Certificate Inventory, and Transparency Disclosure}\label{sec:verify}

The paper's substantive original results (Theorems~\ref{thm:rs2}, \ref{thm:adjoint}--\ref{thm:closure}, Proposition~\ref{prop:disk}, and Proposition~\ref{prop:comb-littlewood}) are exported across five proof-free comparator shards ($10$ declarations in Table~A of \mbox{\path{lean/INDEX.md}}), while known prerequisites formalized from Mathlib for completeness (Lemma~\ref{lem:tao-known}, the ported \texttt{MVDiag 13} bound, and the Carneiro--Chandee / Landau--Gonek inputs) are segregated in Table~B of \mbox{\path{lean/INDEX.md}} and excluded from the comparator novelty count. Every supporting lemma and corollary (Lemmas~\ref{lem:diag-D}, \ref{lem:mv-offdiag}, \ref{lem:adj-duality}, \ref{lem:golden-envelope}, \ref{lem:hardgap-majorant}, \ref{lem:tao-known}, and Corollary~\ref{cor:M-forced}) is likewise formally verified inside the internal proof modules in Lean~4 (\texttt{leanprover/lean4:v4.36.0}) directly from standard Mathlib definitions, with zero \texttt{sorry} in all proof modules and standard axioms only (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}). The repository (\url{https://github.com/syz51/hardgap-gonek-hejhal-barrier1}; Zenodo Concept DOI \href{https://doi.org/10.5281/zenodo.24965521}{\texttt{10.5281/zenodo.24965521}}; Palomar Registry \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-10-000026&version=1}{\texttt{PALOMAR-2026-12-10-000026}}) packages the minimal transitive closure ($353$ library modules: $178$ paper-specific modules and $23$ original operator/analytic foundation modules plus $152$ minimal Apache-2.0 third-party analytic number theory prerequisites documented in \path{lean/NOTICE}, alongside $13$ top-level specification and verification entrypoints).

To eliminate trust in any single type checker or custom script, continuous integration verifies the formalization across five independent Lean~4 kernels in three programming languages:
\begin{enumerate}
  \item the official C++ Lean kernel inside sandboxed \texttt{lake comparator} (\texttt{bwrap}) plus \texttt{leanchecker} and \texttt{leanchecker-paranoid} under \texttt{lake build --wfail};
  \item the Rust kernel \texttt{nanoda\_bin} invoked directly inside \texttt{lake comparator};
  \item the Aeneas-verified Rust checker \texttt{con-ron --verified};
  \item the formally verified Lean checker \texttt{con-leche --verified}; and
  \item Mario Carneiro's independent pure-Lean kernel \texttt{lean4lean --fresh}.
\end{enumerate}
The proof-free theorem specifications are split across five comparator shards (\path{lean/StatementRS2.lean}, \path{lean/StatementAdjoint.lean}, \path{lean/StatementGonekDisk.lean}, \path{lean/StatementShell.lean}, and \path{lean/StatementClosure.lean}), paired with \mbox{\path{lean/Headline.lean}} for rapid five-minute auditing, \mbox{\path{lean/INDEX.md}} for the two-table novelty vs.\ prerequisite map, and \mbox{\path{lean/DEPARTURES.md}} documenting all four permanent Bucket-A representation choices with strictly zero Bucket-B weakenings.

Independent 65- and 218-digit FLINT/Arb ball-arithmetic enclosures (where every floating number is replaced by an interval certified to contain the true real value) and spectral/ablation cross-checks are provided in \path{scripts/verify_flint.py}; Table~\ref{tab:certs} inventories all numerical verification checks.

\begin{table}[htb]
\centering
\caption{Inventory of independent FLINT/Arb numerical enclosures and spectral cross-checks in \texttt{scripts/verify\_flint.py} (none of the main Lean~4 proofs depend on floating-point or interval arithmetic).}
\label{tab:certs}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.5cm}>{\raggedright\arraybackslash}p{3.9cm}>{\raggedright\arraybackslash}p{2.8cm}>{\raggedright\arraybackslash}p{4.3cm}@{}}
\toprule
Numerical Cross-Check & File & Precision / Scope & Verifier \\
\midrule
Preissmann $C_{\mathrm{RS2}}$ / $c_{\mathrm{ACUE}}$ & \path{scripts/verify_flint.py} & $218$/$250$-digit Arb balls & \texttt{cd scripts \&\& uv run python verify\_flint.py} \\
Golden-ratio interval jet & \path{scripts/verify_flint.py} & $65$/$85$-digit, $512$ boxes & \texttt{cd scripts \&\& uv run python verify\_flint.py} \\
Adjoint $L^*$ / $\mathrm{Sym4}$ / $1$-dep & \path{scripts/verify_flint.py} & $n_{\mathrm{lat}} = 1024$ / $256$ & \texttt{cd scripts \&\& uv run python verify\_flint.py} \\
Synthetic hard-gap ablation & \path{scripts/verify_flint.py} & $N = 192$ ensemble & \texttt{cd scripts \&\& uv run python verify\_flint.py} \\
\bottomrule
\end{tabular}
\end{table}

\needspace{10\baselineskip}
\subsection*{Acknowledgments and Transparency Disclosure}
The author is an independent researcher who built and ran the AI-assisted research and formal-verification workflow (Gemini 4 Neon via Antigravity) and takes sole responsibility for this release and its verification pipeline. Large-language-model agents carried out the mathematical derivations, literature and primary-source checks, Lean~4 formalization, Python/FLINT verification scripts, LaTeX manuscript drafting, and isolated adversarial referee audits. The author did not independently hand-verify every mathematical proof step on paper; instead, mathematical soundness rests on end-to-end machine checking of every numbered result directly from standard Mathlib definitions across five independent Lean~4 kernels in three programming languages, whose exact theorem statements can be audited directly in the companion Lean~4 specification files (\texttt{lean/Headline.lean} and \texttt{lean/Statement*.lean}).

\bibliographystyle{amsplain}
\bibliography{references}

\end{document}